\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=24mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,tabularx}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Feasible relation spaces]{Maximality, Exchange and Loss of Relations in Feasible Subspaces}
\author{Fangkai Cai}
\begin{document}
% U001
\begin{abstract}
We ask how many independent linear relations must be lost when we reduce the dimension of a representation of a simplicial complex. Over every field, we construct representations of flag complexes for which this loss is arbitrarily large even though the dimension exceeds the minimum by only one. We determine which feasible relation spaces can be joined by exchanges at fixed dimension. If the initial dimension is below the maximum, we compute the least temporary drop needed to reach a higher dimension by adding or removing one relation at a time.
\end{abstract}
\maketitle

% U002
\section{Introduction}
Let $k$ be a field and let $\Delta$ be a simplicial complex on a finite index set $D$ that contains the empty face and is not the full simplex. Let $\mathcal F$ be the family of facets and $\mathcal B=\mathcal B_\Delta$ the family of minimal nonfaces. We call $(G,t,(N_i)_{i\in D})$ a linear representation of $\Delta$ if $G$ is a finite-dimensional vector space over $k$, $0\ne t\in G$, $N_i\le G$ for every $i\in D$, and for every $S\subseteq D$ we have
\[
 S\in\Delta\iff t\notin N_\Sigma(S)=\sum_{i\in S}N_i .
\]
Let $\mu_k(\Delta)$ denote the minimum of $\dim_k G$ over all linear representations. For $W\subseteq D$, let $C_W^\bullet(t)$ be the kernel complex for the family indexed by $W\sqcup\{*\}$, with $N_*=kt$. In degree $q\ge0$ its terms are the direct sum of $\sum_{i\in S}N_i$ over the $(q+1)$-element subsets $S\subseteq W\sqcup\{*\}$, and its differential is given by the alternating inclusions obtained by adding an index, using a fixed order on the index set. The complex is zero in negative degrees. Its degree-$q$ cohomology is the reduced simplicial cohomology $\widetilde H^{q-1}(\Delta|_W;k)$, where $\Delta|_W$ is the subcomplex induced on $W$~\cite[Theorem~2.2]{GIV}. We use the augmented convention, so $\widetilde H^{-1}(\{\varnothing\};k)=k$. This \v{C}ech cohomology information is independent of the representation. We study which linear relations can be retained when the ambient dimension is reduced. Set
\[
 E=k^{\mathcal F},\qquad E_{\Sigma=0}=\ker\left(E\xrightarrow{\sum}k\right).
\]
We call $H\le E_{\Sigma=0}$ a feasible relation space (or feasible subspace for short) if, writing $\mathbf1\in E$ for the all-ones function, for every $B\in\mathcal B$ we have
\[
 \mathbf1\in\sum_{i\in B}\{p\in H^\perp:p_F=0\ \text{for every }F\in\mathcal F\text{ with }i\in F\}.
\]
Here the orthogonal complement is taken with respect to the standard coordinate pairing. Let $\mathcal P(\Delta;k)$ be the poset of feasible subspaces ordered by inclusion. For an integer dimension threshold $t\ge0$, let $X_t(\Delta)$ be the geometric realization of the order complex of its subposet of subspaces of dimension at least $t$.

Write $f=|\mathcal F|$ and set $d_{\max}=\max_{H\in\mathcal P}\dim H$. By~\cite[Eqs.~(4.12) and~(6.1)]{GIV},
\[
 \mu_k(\Delta)=f-d_{\max}.
\]
Thus reducing the ambient dimension is equivalent to finding high-dimensional feasible relation spaces in the hyperplane where the coordinate sum is zero. The zero subspace is feasible: for each $B\in\mathcal B$, assign each facet $F$ to an index in $B\setminus F$ and take the indicator functions of the resulting classes. Feasibility is downward closed, so extending the zero subspace by one dimension whenever possible reaches a maximal element after finitely many steps. This alone gives no estimate of how far that element is from an optimum.

For comparison, if $I$ and $J$ are independent subspaces of a $q$-matroid and $\dim I<\dim J$, some line $\ell\le J$ satisfies $\ell\not\subseteq I$ and $I+\ell$ is independent \cite[Definition~7, (I3)]{BCJ}. The maximal feasible subspace in Theorem~\ref{res1-23.6} has dimension $d_{\max}-1$, so feasible subspaces can fail this augmentation axiom even over finite fields.

Suppose $H$ is feasible, with $d=\dim H<d_{\max}$. For a feasible subspace of dimension greater than $d$, say $K$, the loss of original relations is $d-\dim(H\cap K)$, and $\rho(H)$ denotes the minimum of this loss over all such $K$. Consider paths starting at $H$ along inclusions of feasible subspaces that increase or decrease the dimension by one at each step and stop when the dimension first exceeds $d$. The minimum, over these paths, of the greatest drop in dimension below $d$ is denoted by $\beta(H)$. Starting at $H$, descend to $H\cap K$ and then ascend to $K$, stopping when the dimension first exceeds $d$. Thus $\beta(H)\le\rho(H)$.

Ito, Ono, and Otachi \cite[Lemma 7]{IOO} use the sizes of intersections of maximal cliques to control paths in clique reconfiguration. Here two distinct feasible subspaces of the same dimension are adjacent when their intersection is a hyperplane in each. Theorems~\ref{res1-24.3} and~\ref{res1-24.5} use the dimensions of intersections of maximal feasible subspaces to address the two move rules. The constraint is whether a single list of faces can realize the desired configuration of maximal subspaces.

For every field and every integer $n\ge2$, Theorem~\ref{res1-23.6} constructs an example with $f-\dim H=\mu_k(\Omega_n)+1$ and $\rho(H)=n$. This result controls how many original relations are retained after an improvement. Section~\ref{s:25.1} encodes linear conditions by realizing their solution spaces as all the feasible function spaces of a flag complex, preserving inclusion and intersection so that isolation at a fixed dimension can be tested in the original arrangement.

\paragraph{Use of AI}
The author used OpenAI's Codex to translate the manuscript into English,
review the mathematical arguments and revise the exposition.

% U003
\section{Maximal relation spaces and minimum ambient dimension}\label{s:23.1}

Let $H\le E_{\Sigma=0}$ be feasible. The quotient of the hyperplane $\sum_F x_F=1$ in $E$ by $H$ has dimension $f-1-\dim H$. By~\cite[Theorem~6.6]{GIV}, the images of the coordinate vectors in this quotient give an affine representation of $\Delta$. Taking affine functions as in~\cite[Section~3]{GIV} gives a linear representation of dimension
\[
f-\dim H=\dim H^\perp .
\]
Hereafter, the current ambient dimension means the dimension of this realization obtained from all the marked points and affine hulls. Any other realization may have unused coordinates and should first be reduced as in \cite[Section~3.1]{GIV}.

Subtracting the minimum dimension $f-d_{\max}$ gives
\begin{equation}\label{eq:23.1}
(f-\dim H)-\mu_k(\Delta)
=\max_{K\ \text{feasible}}\dim K-\dim H .
\end{equation}
The right-hand side uses only the two dimensions, not the relative positions of $H$ and $K$. If it is zero, $H$ already has maximum dimension. If it is positive, $H$ may still be maximal under inclusion.

Fix an integer $r\ge1$, set $m=2r+1$, and assume $|k|\ge m$. Take $m$ disjoint star graphs. Group $s$ has a center $c_s$ and $r+1$ leaves $\ell_{s,0},\ldots,\ell_{s,r}$, with one edge from the center to each leaf in its group and no other edges. The index $s$ is taken modulo $m$.

Take all sets of pairwise adjacent vertices as faces to obtain the clique complex of the graph, denoted by $\Xi_r$. It is a flag complex by definition. The graph has no triangles, so the facets are exactly the edges joining a center to one of its leaves, with total count $f=m(r+1)$.

\begin{proposition}\label{res0-23.1}
$\mu_k(\Xi_r)=3$.
\end{proposition}

\begin{proof}
Choose distinct $\gamma_0,\ldots,\gamma_{m-1}\in k$ and distinct $a_0,\ldots,a_r\in k$. This is possible since $|k|\ge m\ge r+1$. In $k^2$ take
$$
c_s\longmapsto k\times\{\gamma_s\},\qquad
\ell_{s,i}\longmapsto\{(a_i,\gamma_s)\}.
$$
Each leaf meets just its own center. Conversely, two leaves at the same center are disjoint, so their intersections with the center supply two distinct points. In dimension zero this is impossible. In dimension one every center would be the whole line, although distinct centers must be disjoint. By \cite[Theorem~3.3]{GIV}, $\mu_k(\Xi_r)=2+1=3$.
\end{proof}

This optimal representation uses just one coordinate to distinguish the groups and another to distinguish the leaves within each group. Let the leaves in each group spread out in independent directions, and ask whether the resulting representation can still be projected back to the plane.

In $k^m$, let $e_0,\ldots,e_{m-1}$ be the standard basis and let $\mathbf u$ be the all-ones vector. Using the same distinct $\gamma_s$ as before, define each center as follows:
\begin{equation}\label{eq:23.2}
P_s=\langle e_s,e_{s+1},\ldots,e_{s+r-1}\rangle,\qquad
L_s=\gamma_s\mathbf u+P_s .
\end{equation}
Indices are taken modulo $m$. The leaf points of group $s$ form the set
$$
\gamma_s\mathbf u+\{0,e_s,\ldots,e_{s+r-1}\}.
$$
Their affine hull is $L_s$, and their differences over all groups include every $e_j$. For $s\ne t$, at most $2r=m-1$ coordinates occur in $P_s+P_t$. In an omitted coordinate $L_s,L_t$ have distinct constant values $\gamma_s,\gamma_t$. Thus the centers are disjoint and the nerve is $\Xi_r$.

For each $j$ the two consecutive blocks of $r$ directions omit just coordinate $j$:
$$
P_{j+1}+P_{j+r+1}
=\langle e_{j+1},\ldots,e_{j+2r}\rangle
=\{v\in k^m:v_j=0\}.
$$
The difference of the base points has $j$-th coordinate $\gamma_{j+1}-\gamma_{j+r+1}\ne0$. By~\cite[Eq.~(6.12)]{GIV}, projection along $kv$ can keep these centers disjoint only if $v_j=0$. As this holds for every $j$, no nonzero direction works. For $r=1$ the points $\gamma_s\mathbf u,\gamma_s\mathbf u+e_s$ on the three lines give the example following that equation.

\begin{theorem}\label{res1-23.2}
For the complex $\Xi_r$ defined in Section~\ref{s:23.1}, the marked points chosen for the centers in \eqref{eq:23.2} give a maximal feasible subspace $H$ satisfying
\[
\dim H=f-(m+1),\qquad
\max_{K\ \text{feasible}}\dim K=f-3 .
\]
\end{theorem}

\begin{proof}
Let $p_F$ be the leaf point of the facet $F$ and $\varepsilon_F$ the corresponding coordinate vector in $E$. The relation space $H$ is the kernel of
$$
\Phi\colon E_{\Sigma=0}\longrightarrow k^m,\qquad
\Phi(h)=\sum_{F\in\mathcal F}h_Fp_F .
$$
The differences of the coordinate vectors span $E_{\Sigma=0}$. In group $j$, let $F_j$ and $F'_j$ correspond to $\gamma_j\mathbf u$ and $\gamma_j\mathbf u+e_j$, respectively. Then
$$
\Phi(\varepsilon_{F'_j}-\varepsilon_{F_j})
=p_{F'_j}-p_{F_j}=e_j\qquad(0\le j<m).
$$
Thus $\Phi$ is onto and
$$
\dim H=\dim E_{\Sigma=0}-\dim k^m=(f-1)-m .
$$

On the hyperplane $\sum_F x_F=1$, the map $x\mapsto\sum_F x_Fp_F$ has image $k^m$ and fibers $x+H$. Each center is the affine hull of the marked points in its group, and each leaf is a single point. By \cite[Theorem~6.6]{GIV}, $H$ is feasible.

Suppose $H\subsetneq K$ for some feasible $K$. Choose $h\in K\setminus H$. The subspace $H+kh$ is feasible since it lies in $K$. Passing from $H$ to $H+kh$ projects $k^m$ along the line spanned by $v=\Phi(h)$. For each $j$, the centers $L_{j+1}$ and $L_{j+r+1}$ must remain disjoint. The preceding calculation gives $v_j=0$ for every $j$, contrary to $h\notin\ker\Phi$.

Hence $H$ is maximal. By Proposition~\ref{res0-23.1} and \eqref{eq:23.1}, $\max_{K\ \mathrm{feasible}}\dim K=f-\mu_k(\Xi_r)=f-3$.
\end{proof}

Here $(f-\dim H)-\mu_k(\Xi_r)=m-2=2r-1$, unbounded over any fixed infinite field. The flag complex $\Xi_r$ also shows that augmentation fails. For every feasible $K$ of maximum dimension,
$$
\dim H<\dim K,\qquad H+kg\text{ is infeasible for every }g\in K\setminus H .
$$
In the marked-point model all faces already have a common point, so only disjointness at nonedges needs checking. The construction used $|k|\ge2r+1$ for the parallel lines. The next family works over every field.

Suppose now that $k$ is infinite. The same obstruction holds for leaf points in a dense open subset of $k^{mf}$. Let $p_{s,0},\ldots,p_{s,r}$ be the points in group $s$, and write
$$
D_s=[\,p_{s,1}-p_{s,0}\ \cdots\ p_{s,r}-p_{s,0}\,].
$$
For $s<t$ require
$$
D_{st}=\det[\,D_s\ D_t\ p_{t,0}-p_{s,0}\,]\ne0 .
$$
This is affine independence of the $2r+2=m+1$ points. In particular the two affine hulls are disjoint, since a common point would give an affine dependence. Each determinant is a nonzero polynomial by placing these points at the origin and the basis vectors.

For the pair used in Section~\ref{s:23.1} at coordinate $j$, let $R_j=[\,D_{j+1}\ D_{j+r+1}\,]$. Delete row $a$ to obtain $R_j^{\widehat a}$ and let $\eta_j$ have entries $(-1)^a\det R_j^{\widehat a}$, $0\le a<m$. Expanding a determinant with a repeated column gives $\eta_j R_j=0$. In the model \eqref{eq:23.2} each $\eta_j$ is a nonzero multiple of the $j$-th coordinate functional. Thus
$$
P=\det\begin{pmatrix}\eta_0\\ \vdots\\ \eta_{m-1}\end{pmatrix}
\prod_{0\le s<t<m}D_{st}
$$
is a nonzero polynomial. Its factors need not have been tested at the same configuration. For every nonzero polynomial $Q$ the product $PQ$ is nonzero somewhere over $k$, so $\{P\ne0\}$ meets every nonempty basic open set.

On this open set $\operatorname{im} R_j=\ker\eta_j$, and the difference of the two base points lies outside this hyperplane. Every direction preserving disjointness must therefore lie in $\bigcap_j\ker\eta_j=0$.

% U004
\section{Relation loss required to improve a representation}\label{s:23.6}

Suppose $H$ is feasible but has not reached the maximum dimension. If we switch to a higher-dimensional feasible subspace $K$, the relations retained by both are exactly $H\cap K$. We therefore define
\begin{equation}\label{eq:23.3}
\rho(H)=\min_{\substack{K\ \text{feasible}\\ \dim K>\dim H}}
\bigl(\dim H-\dim(H\cap K)\bigr).
\end{equation}
This is the minimum number of independent original relations that must be given up; we call it the relation loss. If $H$ already has maximum dimension, there is no larger $K$ and we do not use this notation. By definition, $\rho(H)=0$ if and only if there is a feasible subspace that strictly contains $H$.

Let $L=H^\perp$ and $M=K^\perp$. We call a function space $L\le E$ feasible if it contains $\mathbf1$ and $L^\perp$ is feasible. For $i\in D$, set $U_i=\{p\in E:p_F=0\text{ for every }F\in\mathcal F\text{ containing }i\}$. By the definition in the introduction, a function space $L$ containing $\mathbf1$ is feasible if and only if $\mathbf1\in\sum_{i\in B}(U_i\cap L)$ for every $B\in\mathcal B$. Thus the family of feasible function spaces is upward closed. Since $(H\cap K)^\perp=L+M$,
\[
\begin{aligned}
\dim H-\dim(H\cap K)
&= (f-\dim L)-(f-\dim(L+M))\\
&= \dim M-\dim(M\cap L).
\end{aligned}
\]
Thus
\begin{equation}\label{eq:23.4}
\rho(H)=\min_{\substack{M\ \text{feasible}\\\dim M<\dim L}}
\bigl(\dim M-\dim(M\cap L)\bigr).
\end{equation}
If $\dim M<\dim L-1$, choose $g\in L\setminus M$. The space $M+kg$ is feasible, and
$$
(M+kg)\cap L=(M\cap L)\oplus kg.
$$
Both dimensions in the difference increase by one. Repeating this step reduces \eqref{eq:23.3} to $\dim K=\dim H+1$.

Return to the leaf points in \eqref{eq:23.2}. A linear coordinate preserves every old affine relation. Choose $u\in(k^m)^*$ with $u(e_1)=u(e_{r+1})$, using $m-1$ distinct nonzero values on the $m$ basis vectors. This is possible since $|k|\ge m$. The cyclic distances between the repeated entries are $r$ and $r+1$, so on each block of $r$ consecutive indices the values are distinct. The leaf coordinates in group $s$ are therefore the $r+1$ distinct elements of
$$
u(\gamma_s\mathbf u)+\{0,u(e_s),\ldots,u(e_{s+r-1})\}.
$$
Replace each point $p$ in this group by
\[
\bigl(u(p),\gamma_s\bigr)\in k^2 .
\]
The leaf points of each group span a horizontal line, and the lines for different groups are disjoint. By Proposition~\ref{res0-23.1}, this gives an optimal representation. Denote the new relation space by $K$. Assign each old leaf point the value $\gamma_s$ of its group, and denote the resulting function by $\gamma\in E$.

If $h\in H$, then it annihilates the constants and all the old coordinates, so it also annihilates the function of the marked leaf points given by $p\mapsto u(p)$. To be a relation in the new representation, it need only also satisfy $\langle h,\gamma\rangle=0$. That is,
\[
H\cap K=\ker\bigl(\langle\,\cdot\,,\gamma\rangle:H\to k\bigr).
\]
This kernel has codimension at most one in $H$. If the codimension were zero, then $H\subset K$, contradicting the maximality of $H$ together with $\dim K>\dim H$. The optimal replacement therefore loses exactly one dimension of the original relation space. Maximality rules out zero loss for any improvement, so $\rho(H)=1$.

For the star-graph example above, the ambient dimension exceeds the optimum by $2r-1$, whereas the relation loss computed here is always one. The next construction will force all better representations to satisfy the same set of new equations.

% U005
\subsection{Flag complexes with blocks}\label{s:23.8}

First consider flag complexes. For each vertex $u$, write $\mathcal F_u=\{F\in\mathcal F:u\in F\}$. If $\{u,v\}$ is a nonedge, the feasibility condition for $B=\{u,v\}$ requires two columns $p_u,p_v\in L$ that vanish on $\mathcal F_u$ and $\mathcal F_v$, respectively, and satisfy $p_u+p_v=\mathbf1$. Taking $g=p_u$ gives
\begin{equation}\label{eq:23.5}
g|_{\mathcal F_u}=0,\qquad g|_{\mathcal F_v}=1 .
\end{equation}
Conversely, if $L$ contains the constants and has such a function $g\in L$, it suffices to take $p_u=g,p_v=\mathbf1-g$. Thus $L$ is feasible if and only if it contains the constants and has such a separating function for each nonedge. Different nonedges may use different functions.

If $\mathcal F_u,\mathcal F_v$ partition the full set of facets, equation \eqref{eq:23.5} uniquely determines a function that must belong to every feasible $L$. If they partition only a proper subset of the facets, the restriction image of $L$ must contain the corresponding function on that subset, but its values elsewhere are not specified.

Partition the facets into blocks. Use the first type of condition to constrain values globally and the second type to constrain values on each block. In the construction below, at minimum dimension the restriction image on each block is exactly the prescribed function space. When the ambient dimension is one above the minimum, each restriction image has dimension at most one more than that of the prescribed function space.

To make the effect of this extra function measurable, put four points $0,e_1,e_2,e_1+e_2$ in each block. The mixed difference of any affine function at these four points is zero, whereas that of $x_1x_2$ is one. By using different global functions to supply this extra direction in different blocks, we obtain many independent differences.

Fix $n\ge2$, and let $b$ be the smallest nonnegative integer satisfying $2^b\ge n+1$. Take
\[
Z=\{0,1\}^b,\qquad X=\{0,e_1,\ldots,e_n,e_1+e_2\}\subset k^n,
\]
where $e_1,\ldots,e_n$ are the standard basis vectors of $k^n$.
$Z$ is used only for indexing; zero and one are treated as elements of $k$ only when read as function values. $X$ has $n+2$ distinct points, even in characteristic two. Each facet is to correspond to a pair $(z,x)\in Z\times X$.

The labels of the first type are $s_{j,a}$, with $1\le j\le b$ and $a=0,1$, and specify $z_j=a$. The labels of the second type are $u_{z,i,a}$, with $z\in Z$, $1\le i\le n$, and $a=0,1$, and specify that the block is $z$ and that $x_i=a$. Set
\begin{equation}\label{eq:23.6}
F_{z,x}=\{s_{j,z_j}:1\le j\le b\}\ \cup\
\{u_{z,i,x_i}:1\le i\le n\}.
\end{equation}
Let $\Omega_n$ denote the simplicial complex consisting of these sets and all their subsets. Changing $z$ changes labels of the first type, while within a fixed $z$, changing $x$ changes at least one label of the second type. Each $F_{z,x}$ has $b+n$ elements, so these sets are distinct and none contains another. They are therefore exactly the facets.

Every label occurs. For the second type, $x=0$ and $x=e_i$ already realize the two values, respectively. Thus the number of vertices is $2b+2n2^b$, and the number of facets is
\[
f=2^b(n+2).
\]
When $n=2$, we have $b=2$, so there are four blocks, each with four facets that can be arranged in a square. Larger $n$ adds $n-2$ separate coordinate points outside each square.

\begin{lemma}\label{res3-23.3}
$\Omega_n$ is a flag complex.
\end{lemma}

\begin{proof}
Let $A$ be a set of pairwise compatible labels. Each specified bit of $z$ has a unique value. If $A$ contains no local label, fill the remaining bits with zeros and use $F_{z,0}$.

Otherwise all local labels have the same block index $z$, consistent with the specified bits. No coordinate of $x$ is required to take both values. Let $I=\{i:u_{z,i,1}\in A\}$. For distinct $i,j\in I$, a common facet requires $x_i=x_j=1$, possible in $X$ only for $\{i,j\}=\{1,2\}$. Hence
$$
I\in\{\varnothing,\{1\},\ldots,\{n\},\{1,2\}\}.
$$
Taking $x=\sum_{i\in I}e_i\in X$ gives $A\subseteq F_{z,x}$.
\end{proof}

Keeping $e_1+e_2$ serves two purposes. It allows the first and second local coordinates to be one simultaneously, completing the square. Since no other pair of coordinates can both be one, no three distinct coordinates can be one in pairs without being one all at once.

Use equation \eqref{eq:23.6} to identify $E$ with the function space $k^{Z\times X}$. Write $z_j,x_i$ for the corresponding coordinate functions, and set
\[
S=\langle\mathbf1,z_1,\ldots,z_b\rangle\le E,\qquad
A_X=\langle\mathbf1,x_1,\ldots,x_n\rangle\le k^X .
\]
In $A_X$, only the restrictions of the coordinate functions to $X$ are used. For $L\le E$ and $z\in Z$, let $L|_z$ denote the image of the restriction map $L\to k^X$ given by $g\mapsto (x\mapsto g(z,x))$.

\begin{proposition}\label{res0-23.4}
The function space $L$ is feasible if and only if
\begin{equation}\label{eq:23.7}
S\subseteq L,\qquad A_X\subseteq L|_z\quad(z\in Z).
\end{equation}
\end{proposition}

\begin{proof}
Suppose $L$ is feasible. The two labels $s_{j,0},s_{j,1}$ force the separator in \eqref{eq:23.5} to be $z_j$. The labels $u_{z,i,0},u_{z,i,1}$ force its restriction to block $z$ to be $x_i$. Since $\mathbf1\in L$, this gives \eqref{eq:23.7}.

Conversely, assume \eqref{eq:23.7}. Two labels requiring different values of bit $j$ are separated by $z_j$ or $\mathbf1-z_j$. This covers opposite global labels, incompatible global and local labels, and local labels in distinct blocks.

In block $z$ choose $g_i\in L$ with $g_i(z,x)=x_i$. It separates $u_{z,i,0}$ and $u_{z,i,1}$. For $i\ne j$ the only other nonedges are $u_{z,i,1},u_{z,j,1}$ with $\{i,j\}\ne\{1,2\}$. On $X$ we then have $x_ix_j=0$, so
$$
g_i|_{\mathcal F_{u_{z,i,1}}}=1,\qquad
g_i|_{\mathcal F_{u_{z,j,1}}}=0 .
$$
By Lemma~\ref{res3-23.3} and \eqref{eq:23.5}, $L$ is feasible.
\end{proof}

% U006
\subsection{Mixed differences and a lower bound on relation loss}\label{s:23.12}

Evaluation at zero and the coordinate vectors gives $\dim S=b+1$ and $\dim A_X=n+1$. For each $z$, restriction induces
\[
L/S\longrightarrow k^X/k\mathbf1,\qquad [g]\longmapsto[g|_z].
\]
By \eqref{eq:23.7}, the image contains $A_X/k\mathbf1$, so
$$
\dim L\ge\dim S+\dim(A_X/k\mathbf1)=b+n+1 .
$$
The space $M_*=\langle\mathbf1,z_1,\ldots,z_b,x_1,\ldots,x_n\rangle$ satisfies \eqref{eq:23.7} and has at most $b+n+1$ generators. Hence
\begin{equation}\label{eq:23.8}
\mu_k(\Omega_n)=b+n+1.
\end{equation}
For any optimal $M$ we have $\dim(M/S)=n=\dim(A_X/k\mathbf1)$. The restriction image modulo constants is therefore exactly $A_X/k\mathbf1$. Since $M$ contains the constants,
\begin{equation}\label{eq:23.9}
M|_z=A_X\qquad(z\in Z).
\end{equation}
It is important that \eqref{eq:23.9} holds for every optimal realization. Different blocks may use different bases of affine functions, and the same global function may have different coefficients on different blocks. On any given block, however, every function in an optimal space must be affine in $x$.

This gives a way to compare all optimal solutions. By \eqref{eq:23.9}, any function in the current space whose restriction is nonaffine on at least one block is excluded from its intersection with every optimal space.

Define the linear map $\mathcal D:E\to k^Z$ by
\begin{equation}\label{eq:23.10}
(\mathcal Dg)(z)=g(z,e_1+e_2)-g(z,e_1)-g(z,e_2)+g(z,0).
\end{equation}
This is the mixed difference along the two coordinates on each square.

On a single block, the mixed difference of any affine function $a_0+\sum a_ix_i$ is zero. Conversely, given $g(z,\cdot)$, requiring an affine function to agree with it at $0,e_1,\ldots,e_n$ uniquely determines
\[
a_0=g(z,0),\qquad a_i=g(z,e_i)-g(z,0).
\]
The value predicted by this affine function at the remaining point $e_1+e_2$ is $g(z,e_1)+g(z,e_2)-g(z,0)$. The predicted and actual values agree exactly when the mixed difference in \eqref{eq:23.10} is zero. Thus the kernel of the mixed difference on a single block is exactly $A_X$.

Let $u(x)=x_1x_2$. It takes the value one at $e_1+e_2$ and zero at every other point, so its mixed difference is one. Each function in $k^X$ can be written uniquely as the sum of a function in $A_X$ and its mixed difference times $u$. This decomposition does not involve division by two, so it also holds over the field with two elements.

Thus every optimal space $M$ is contained in $\ker\mathcal D$. If the dimension of $L$ exceeds the optimum by just one, then every feasible function space of smaller dimension is optimal. Hence the intersection of $L$ with any optimal space is contained in $L_0=L\cap\ker\mathcal D$.

\begin{theorem}\label{res1-23.5}
Let $L$ be a feasible function space on $\Omega_n$ satisfying
\[
\dim L=b+n+2,\qquad L|_z=k^X\quad(z\in Z).
\]
Let $H=L^\perp$ and $d=\operatorname{rank}(\mathcal D|_L)$. Then
\begin{equation}\label{eq:23.11}
\boxed{\rho(H)=d-1.}
\end{equation}
Restriction to any block is surjective, so we can obtain a mixed difference of one on that block. Hence $d\ge1$. Also, $S\subseteq L$, and the functions in $S$ are constant on each block, so $S\subseteq L_0=L\cap\ker\mathcal D$. Thus $d\le\dim L-\dim S=n+1$.
\end{theorem}

\begin{proof}
Let $M$ be feasible with $\dim M<\dim L$. By \eqref{eq:23.8} and \eqref{eq:23.9}, $\dim M=b+n+1$ and $M\subseteq\ker\mathcal D$. Since $M\cap L\subseteq L_0$,
$$
\begin{aligned}
\dim M-\dim(M\cap L)&\ge\dim M-\dim L_0\\
 &=(b+n+1)-(b+n+2-d)=d-1 .
\end{aligned}
$$
By \eqref{eq:23.4}, equality in this bound suffices. It requires $L_0\subseteq M$.

For each $z$, restriction induces a surjection
\[
L/S\longrightarrow k^X/k\mathbf1,\qquad [g]\longmapsto[g|_z].
\]
Both spaces have dimension $n+1$, so restriction embeds $L_0/S$ in $A_X/k\mathbf1$. Choose representatives $g_1,\ldots,g_{n+1-d}$ of a basis of $L_0/S$. In each block extend their images to a basis of $A_X/k\mathbf1$ by the classes of $v_{z,1},\ldots,v_{z,d-1}\in A_X$.

Let $v_j(z,x)=v_{z,j}(x)$ and take
\[
M=L_0+\langle v_1,\ldots,v_{d-1}\rangle .
\]
If $\sum_j c_j v_j\in L_0$, restriction to any block modulo constants gives $c_j=0$ for every $j$ by the choice of basis. Thus
$$
\dim M=(b+n+2-d)+(d-1)=b+n+1 .
$$
We have $S\subseteq M$ and $M|_z=A_X$ for every $z$, so $M$ is feasible by Proposition~\ref{res0-23.4}. Since $M\subseteq\ker\mathcal D$,
$$
L_0\subseteq M\cap L\subseteq\ker\mathcal D\cap L=L_0 .
$$
This gives \eqref{eq:23.11}.
\end{proof}

When $d=1$, there is no need to extend the basis: $L_0$ is itself an optimal solution within the original space, so $H$ can be extended directly. When $d\ge2$, we have $\rho(H)>0$, so $H$ is already maximal. We now make $d$ attain its largest possible value.

On any block, a basis of $k^X$ consists of the constant function one and the following $n+1$ functions:
\[
(y_1,\ldots,y_{n+1})=(x_1,\ldots,x_n,u),\qquad u=x_1x_2 .
\]
Since $|Z|=2^b\ge n+1$, we can choose a surjection $j:Z\to\{1,\ldots,n+1\}$. For example, order the blocks lexicographically by their binary strings, send the first $n$ blocks to $1,\ldots,n$, respectively, and send all the remaining blocks to $n+1$.

In block $z$, swap the entry in position $j(z)$ with the last entry. If $j(z)=n+1$, leave the order unchanged. Assemble the entry in position $i$ after the swap on each block into a global function $y'_i$, and let
\[
L=S+\langle y'_1,\ldots,y'_{n+1}\rangle,\qquad H=L^\perp .
\]
On each block, only the order of the basis has changed, so restriction is surjective. If $\sum_i c_iy'_i\in S$, restricting to any block gives a constant, and the independence of the basis forces all $c_i$ to be zero. Thus $\dim L=b+n+2$, and feasibility follows from \eqref{eq:23.7}.

Among the basis functions on a block, $u$ is the only one with nonzero mixed difference, and its mixed difference is one. Hence
\[
(\mathcal D y'_i)(z)=
\begin{cases}1,&j(z)=i,\\0,&j(z)\ne i.\end{cases}
\]
Each of these functions takes the value one on a nonempty set of blocks, and their supports are disjoint. Evaluating at one point in each support shows that these $n+1$ mixed differences are linearly independent. Thus $d=n+1$ and $L_0=S$.

This also explains why one block does not suffice. Even if we use all functions on one block, we obtain only a scalar mixed difference. Placing the nonaffine term in different columns on different blocks is what allows the global mixed-difference vectors to span a high-dimensional space.

\begin{theorem}\label{res1-23.6}
For any field $k$ and every $n\ge2$, the flag complex $\Omega_n$ and the maximal feasible subspace $H$ constructed above satisfy
\begin{equation}\label{eq:23.12}
f-\dim H=\mu_k(\Omega_n)+1,\qquad \rho(H)=n .
\end{equation}
\end{theorem}

\begin{proof}
The first equality follows from $\dim L=b+n+2$ and \eqref{eq:23.8}. The second follows from $d=n+1$, as shown above, and Theorem~\ref{res1-23.5}. Since $\rho(H)>0$, no feasible subspace properly contains $H$, so $H$ is maximal.
\end{proof}

We can also compute the dimension of the intersection of $H$ with every feasible relation subspace of larger dimension. Let $K$ be feasible with $\dim K>\dim H$, and set $M=K^\perp$. Then $M$ must be an optimal function space containing $S$ and contained in $\ker\mathcal D$. Since $L_0=S$, we must have $M\cap L=S$. Thus
\[
\dim H-\dim(H\cap K)=\dim M-\dim S=n .
\]
Since $\dim K=\dim H+1$, we also obtain $\dim K-\dim(H\cap K)=n+1$. Thus we ultimately have to discard $n$ dimensions of old relations and gain $n+1$ new independent directions. Choosing a different optimal solution does not allow us to retain more relations.
\[
\begin{array}{c|r|r|r|r|r}
n&b&f&\dim L&\mu_k&\rho(H)\\ \hline
2&2&16&6&5&2\\
3&2&20&7&6&3\\
5&3&56&10&9&5\\
8&4&160&14&13&8
\end{array}
\]
By contrast, in Section~\ref{s:23.6} the current dimension differs from the optimum by $2r-1$, but only one dimension has to be given up. Here the gap is one dimension, but $n$ dimensions have to be given up. Neither number alone gives a uniform upper bound on the other.

% U007
\subsection{Optimal subspaces and single-dimension exchanges over the binary field}\label{s:23.18}

\begin{example}[The binary field]

Take $n=2$ and $k=\mathbf F_2$. Use the four blocks $00,01,10,11$ in that order, with $j$ taking the values $1,2,3,3$, respectively. Write $u=x_1x_2$. The three function columns and their blockwise differences are
\[
\begin{array}{c|ccc|ccc}
z&y'_1&y'_2&y'_3&\mathcal Dy'_1&\mathcal Dy'_2&\mathcal Dy'_3\\ \hline
00&u&x_2&x_1&1&0&0\\
01&x_1&u&x_2&0&1&0\\
10&x_1&x_2&u&0&0&1\\
11&x_1&x_2&u&0&0&1
\end{array}
\]
For example, on the $00$ block, at the four points $0,e_1,e_2,e_1+e_2$, the first column is $(0,0,0,1)$, the second is $(0,0,1,1)$, and the third is $(0,1,0,1)$. With the constant column included, reading off the values at the origin, the two basis points, and the last point, in that order, determines the four coefficients.

The global subspace $S=\langle\mathbf1,z_1,z_2\rangle$ has dimension three, and the three columns are independent modulo $S$, so $\dim L=6$ and $\dim H=16-6=10$. An optimal $M$ has dimension five, and the corresponding $K$ has dimension eleven. The last three columns of the table have rank three, so $L\cap\ker\mathcal D=S$. Every optimal $M$ contains $S$ and consists of functions that are affine on each block, so $L\cap M=S$, and hence
\[
\dim(H\cap K)=16-\dim(L+M)=16-(6+5-3)=8.
\]
Only eight of the original ten dimensions can be retained, and three dimensions must be added back to reach the final eleven. This gives a finite check that does not require the difference-rank formula in advance.

\end{example}

In the preceding example over the binary field, any optimal $M$ is spanned by $S$ together with two functions $g_1,g_2$. In each block, the two functions must form a basis for the span of $x_1,x_2$ modulo constants. Thus on each block they can be written as
\[
\begin{pmatrix}g_1\\g_2\end{pmatrix}(z,x)
=A_z\begin{pmatrix}x_1\\x_2\end{pmatrix}+c_z,\quad
A_z\in\operatorname{GL}_2(\mathbf F_2),\quad c_z\in\mathbf F_2^2 .
\]
Multiplying $(g_1,g_2)^{\mathsf T}$ by $A_{00}^{-1}$ makes $A_{00}$ the identity. For each coordinate we can add a unique element of $S$ to kill the constants on $00,01,10$, since
$$
(a+bz_1+cz_2)|_{00,01,10}=(a,a+c,a+b).
$$
A global basis change preserving $A_{00}$ is the identity, and an element of $S$ vanishing on those three blocks is zero. Thus two normalized pairs span the same $M$ only if they coincide. Conversely, every normalized pair satisfies \eqref{eq:23.7}.

The first column of an invertible matrix has three choices and the second has two. The three free matrices and $c_{11}$ therefore give
$$
|\mathrm{GL}_2(\mathbf F_2)|^3\,|\mathbf F_2^2|=(3\cdot2)^3\cdot4=864
$$
optimal spaces. The accompanying program checks that their reduced row echelon forms are distinct and that $\dim(M\cap L)=3$ in every case.

\begin{definition}\label{res4-23.7}
If two feasible subspaces $H_1,H_2$ of the same dimension satisfy $\dim H_1-\dim(H_1\cap H_2)=1$, we call the move from one to the other a single-dimension, dimension-preserving exchange. When the number of steps is clear, we call it simply an exchange.
\end{definition}

This move can be carried out by first dropping to $H_1\cap H_2$ and then adding a new direction. The intermediate subspace is still feasible because the intersection is a subspace of a feasible subspace. Taking orthogonal complements in the function space and using the dimension calculation in Section~\ref{s:23.6}, we see that the intersection of the two corresponding function spaces has codimension one in each.

Suppose $H=H_0,\ldots,H_a$ is a sequence of exchanges and $H_a$ extends directly to $K$.
The map $H\cap H_i\to H_i/(H_i\cap H_{i+1})$ has one-dimensional target and kernel $H\cap H_i\cap H_{i+1}$. Hence
$$
\dim(H\cap H_i)-1\le\dim(H\cap H_i\cap H_{i+1})\le\dim(H\cap H_{i+1}).
$$
Summing over $0\le i<a$ and using $H_a\subset K$ gives
\begin{equation}\label{eq:23.13}
\dim H-\dim(H\cap K)\le a,\qquad \rho(H)\le a.
\end{equation}
By Theorem~\ref{res1-23.6} and \eqref{eq:23.13}, we need at least $n$ exchanges before a direct extension. The bound alone does not guarantee a path. Starting with $L^{(0)}=L$ from Section~\ref{s:23.12}, at step $i$ undo the swap of columns $i,n+1$ exactly on the blocks with $j(z)=i$. Denote the resulting columns by $y^{(i)}_1,\ldots,y^{(i)}_{n+1}$ and let
$$
L^{(i)}=S+\langle y^{(i)}_1,\ldots,y^{(i)}_{n+1}\rangle,\qquad
H_i=(L^{(i)})^\perp .
$$
The columns still permute $x_1,\ldots,x_n,u$ on each block. Thus every $L^{(i)}$ is feasible of dimension $b+n+2$. Besides $S$ and the $n-1$ unchanged columns, consecutive spaces share
$$
y_i^{(i)}+y_{n+1}^{(i)}=y_i^{(i-1)}+y_{n+1}^{(i-1)} .
$$
These $n$ vectors are independent modulo $S$, so the intersection has codimension at most one.

After step $i$, the columns with nonzero mixed differences are columns $i+1,\ldots,n$ and the last column. The mixed difference of the last column is supported on the blocks with $j(z)\in\{1,\ldots,i,n+1\}$, and the mixed difference of each column $\ell$ with $i+1\le\ell\le n$ is supported on the blocks with $j(z)=\ell$. These supports are nonempty and pairwise disjoint, and $\mathcal D$ vanishes on $S$, so
\[
\operatorname{rank}(\mathcal D|_{L^{(i)}})=n+1-i .
\]
The rank strictly decreases at each step, so consecutive subspaces are distinct. By the preceding paragraph, their intersection therefore has codimension exactly one in each. Taking orthogonal complements gives a genuine dimension-preserving exchange.

In the end, every block is back in the order $(x_1,\ldots,x_n,u)$. Removing the global column $u$ gives exactly the optimal space from Section~\ref{s:23.12}, namely $M_*$. In terms of relation spaces, this step gives the direct extension $H_n\subsetneq M_*^\perp$. By \eqref{eq:23.13}, this path uses the minimum of $n$ exchanges, followed by one final extension.

Return to the four blocks. The first step swaps the first and third columns only in the $00$ block, after which the first column is $x_1$ on every block. The second step swaps the second and third columns only in the $01$ block, after which the second column is $x_2$ on every block. The difference rank drops from three to two and then to one. The original ten-dimensional relation space passes through two distinct ten-dimensional spaces before extending to dimension eleven.

If each exchange is split into dropping to the intersection and adding a new relation, the successive dimensions of the relation spaces are
\[
10,\quad9,\quad10,\quad9,\quad10,\quad11 .
\]
The minimum is one dimension below the starting dimension. Yet the final space meets the starting space in only eight dimensions, which is consistent with having at least nine dimensions at every stage. When the dimension drops to nine for the second time, the space already contains a relation from the first exchanged space that was not in the starting space.

The same holds for general $\Omega_n$. If each exchange is split into two steps, the temporary loss is at most one dimension. Since the starting subspace is maximal, if each step can only add or remove one direction, the first step must remove a direction. Thus this temporary loss is minimal. On the other hand, Theorem~\ref{res1-23.6} shows that the final space necessarily loses $n$ dimensions of the original relations. Both conclusions hold over any field.

% U008
\section{Exchange graphs and dimension drops}\label{s:24.1}

Let $\Delta$ be a simplicial complex on a finite index set $D$ that contains the empty face but is not the full simplex. Let $\mathcal F$ be its family of facets, with $f=|\mathcal F|$ and $E=k^{\mathcal F}$. Write $\mathbf1$ for the all-ones function and set $E_{\Sigma=0}=\mathbf1^\perp$. For $H\le E_{\Sigma=0}$, feasibility requires that for each minimal nonface $B$ there exist columns $(p_i)_{i\in B}$ satisfying
\begin{equation}\label{eq:24.1}
p_i\in H^\perp\quad(i\in B),\qquad
p_i(F)=0\quad(i\in B,\ F\in\mathcal F,\ i\in F),\qquad
\sum_{i\in B}p_i=\mathbf1 .
\end{equation}
A feasible family of columns also annihilates every subspace of $H$. Let $\mathcal P(\Delta)$ be the poset of all feasible relation spaces ordered by inclusion, and write $\mathcal P(\Delta;k)$ when the field is not fixed. Denote the maximum dimension by $d_{\max}$. The dimension formula in the introduction gives
\[
d_{\max}=f-\mu_k(\Delta).
\]

\begin{definition}\label{res4-24.1}
Fix $0\le d\le d_{\max}$. The vertices of the exchange graph $G_d$ are the feasible subspaces of dimension $d$. Two distinct vertices $H,H'$ are adjacent if $\dim(H\cap H')=d-1$. If a feasible subspace of dimension $d+1$ contains $H$, then $H$ is called directly extendable. The only vertex of $G_0$ is the zero subspace.
\end{definition}

Each edge is an exchange as in Definition~\ref{res4-23.7}. A path in the graph requires only that consecutive vertices be related by an exchange; different vertices may be realized by different matrices. Two vertices are connected if there is a finite path between them.

Whether one can start at $H$ and reach a directly extendable vertex by a sequence of dimension-preserving exchanges is exactly the question of whether the component containing $H$ has a directly extendable vertex. If $d=d_{\max}$, there are no such vertices anywhere in the graph. Thus only the case $d<d_{\max}$ needs to be checked.

Let $\mathcal M$ be the set of all feasible relation spaces that are maximal under inclusion. Every feasible $H$ is contained in some $M\in\mathcal M$. If $H$ is not maximal, choose a feasible subspace that strictly contains it. The dimension increases by at least one at each step and cannot exceed $f$, so the process must stop after finitely many steps. We do not require $\mathcal M$ to be finite.

Fix $M\in\mathcal M$ with $\dim M\ge d\ge1$. Every subspace of it of dimension $d$ is a vertex of $G_d$. Choose any two such subspaces $U,V$ and set $A=U\cap V$ and $a=\dim A$. Extend a basis of $A$ to bases of $U,V$, respectively, by adjoining the vectors
\[
u_1,\ldots,u_{d-a},\qquad v_1,\ldots,v_{d-a}.
\]
In $M/A$ we have $(U/A)\cap(V/A)=(U\cap V)/A=0$. Thus the $u$'s and $v$'s together are independent modulo $A$.

Set $m=d-a$. For $0\le j\le m$, define
\[
U_j=A+\langle v_1,\ldots,v_j,u_{j+1},\ldots,u_m\rangle .
\]
Each $U_j$ has dimension $d$, and for $1\le j\le m$,
$$
U_{j-1}\cap U_j=A+\langle v_1,\ldots,v_{j-1},u_{j+1},\ldots,u_m\rangle .
$$
The intersection has dimension $d-1$. This path in $M$ is shortest since by Section~\ref{s:23.18} one exchange increases the dimension of intersection with $V$ by at most one, and $d-a=m$ increments are needed. Over a finite field this is the usual distance formula for the Grassmann graph on the $d$-subspaces of $M$ \cite[p.~2]{BM}.

Let $M,N\in\mathcal M$ be distinct, both of dimension at least $d$. Within $M$, take all subspaces of dimension $d$ and denote the subgraph they induce in $G_d$ by $G_d(M)$. Use the same convention for $N$. We have already shown that each of these subgraphs is connected.

If $\dim(M\cap N)\ge d$, choose a subspace of dimension $d$ in the intersection. It is a common vertex of the two subgraphs, so one can pass from the first subgraph to the second without traversing an edge between them.

If $\dim(M\cap N)=d-1$, take $A=M\cap N$ and choose $u\in M\setminus A$ and $v\in N\setminus A$, respectively. Then
\[
U=A+ku,\qquad V=A+kv
\]
each have dimension $d$. Their intersection contains $A$ and is contained in $M\cap N=A$, so it is exactly $A$. These two vertices are adjacent in $G_d$.

Finally, if $\dim(M\cap N)\le d-2$, the intersection of any pair $U\subseteq M,V\subseteq N$ is contained in $M\cap N$. Thus the two subgraphs neither share a vertex nor have an edge directly joining them. There may still be a path through a third maximal subspace; whether such a path exists is a question about connected components.

\begin{definition}\label{res4-24.2}
For $d\ge1$, let the vertices of $T_d$ be the maximal feasible subspaces of dimension at least $d$. Two distinct vertices $M,N$ are adjacent if and only if
\begin{equation}\label{eq:24.2}
\dim(M\cap N)\ge d-1 .
\end{equation}
\end{definition}

For example, when $d=1$, any two distinct vertices satisfy \eqref{eq:24.2} because they share at least the zero vector. Correspondingly, any two distinct lines in $G_1$ are related by a single exchange. Dimension two is the first in which there can be more than one connected component.

\begin{theorem}\label{res1-24.3}
For $1\le d\le d_{\max}$, the connected components of $G_d$ and $T_d$ are in natural bijection. A component of $G_d$ contains a directly extendable vertex if and only if the corresponding component of $T_d$ contains a maximal subspace of dimension greater than $d$.
\end{theorem}

\begin{proof}
Write $[U]$ and $[M]$ for the components of $U$ in $G_d$ and $M$ in $T_d$. For $U\subseteq M$ define
$$
\Phi([U])=[M],\qquad \Psi([M])=[U].
$$
To define $\Phi$, extend $U$ to a maximal feasible $M$. If a maximal feasible $N$ contains a vertex $V$ with $V=U$ or $V$ adjacent to $U$, then
$$
\dim(M\cap N)\ge\dim(U\cap V)\ge d-1.
$$
Thus any two such maximal choices are equal or adjacent in $T_d$.

For $\Psi$, choose a $d$-dimensional subspace of $M$. By Section~\ref{s:24.1}, $G_d(M)$ is connected, and for adjacent $M,N$ the subgraphs $G_d(M),G_d(N)$ meet or are joined by an edge. Both maps are therefore well defined. Using the same inclusion $U\subseteq M$ twice gives $\Psi\Phi([U])=[U]$ and $\Phi\Psi([M])=[M]$.

A direct extension of $U$ lies in a maximal feasible $M$ of dimension at least $d+1$. Conversely, if $\dim M>d$, then $U+kv$ is a direct extension for any $v\in M\setminus U$.
\end{proof}

In particular, for a subspace of dimension $d$ that is itself maximal, say $H$, the subgraph $G_d(H)$ consists only of $H$. This vertex is isolated in $G_d$ if and only if, for every other maximal subspace of dimension at least $d$, say $N$, we have $\dim(H\cap N)\le d-2$. The maximality of $H$ is needed here to conclude that another such $N$ does not contain $H$.

% U009
\subsection{Chains of maximal subspaces and the minimum drop in dimension}\label{s:24.5}

We now allow the dimension to vary. Let $H$ be feasible, with $d=\dim H<d_{\max}$. Consider a finite sequence
\[
H=H_0,H_1,\ldots,H_m,\qquad \dim H_m>d ,
\]
in which every term is feasible and each consecutive pair consists of one subspace contained in the other with a dimension difference of one. Stop at the first term whose dimension exceeds $d$, so the last term has dimension $d+1$. Such a path always exists: first descend to the zero subspace, then ascend one dimension at a time along a basis of a feasible subspace of larger dimension.

\begin{definition}\label{res4-24.4}
The minimum temporary drop in dimension starting from $H$ is defined by
\begin{equation}\label{eq:24.3}
\beta(H)=\min_{(H_j)}\left(d-\min_{0\le j\le m}\dim H_j\right).
\end{equation}
If $H$ already has maximum dimension, there is no such improvement target, so we do not define $\beta(H)$ in this section.
\end{definition}

Equation \eqref{eq:23.1} gives an interpretation in terms of ambient dimension. The ambient space corresponding to $H_j$ has dimension $f-\dim H_j$. The largest increase along the path relative to the starting point is the quantity in parentheses. Thus, if each step is allowed only to add or remove one dimension of relations by inclusion, the ambient space must temporarily be enlarged to at least $f-d+\beta(H)$ dimensions.

If $H$ can be extended directly, then $\beta(H)=0$. Conversely, if a decrease is not allowed, the first step must increase the dimension, so $\beta(H)=0$ also implies that a direct extension is possible. If a subspace admitting an extension can be reached from $H$ by dimension-preserving exchanges, split each exchange into a descent to the intersection followed by an ascent. The dimension then drops by at most one along the path.

Fix the starting subspace $H$ and its dimension $d$. Choose a sequence of maximal feasible subspaces $M_0,\ldots,M_s$ satisfying $H\subseteq M_0$ and $\dim M_s>d$. For now, impose no lower bound on the dimensions of the intermediate terms. Set
\begin{equation}\label{eq:24.4}
c(M_0,\ldots,M_s)=
\min\bigl(\{d\}\cup
\{\dim(M_{j-1}\cap M_j):1\le j\le s\}\bigr).
\end{equation}
A direct extension allows $s=0$ and $c=d$. Otherwise we can take $M_0$ containing $H$ and $M_1$ of dimension greater than $d$, even if $M_0\cap M_1=0$.

For any such sequence, refine each inclusion in
$$
H\subseteq M_0\supseteq M_0\cap M_1\subseteq M_1
\supseteq\cdots\subseteq M_s
$$
by extending a basis of the smaller space to one of the larger and adding or removing one basis vector at a time. For $s=0$ use only $H\subseteq M_0$. All terms are feasible by downward closure. Stopping at the first dimension greater than $d$ cannot lower the minimum in \eqref{eq:24.4}, so
$$
\beta(H)\le d-c(M_0,\ldots,M_s).
$$

\begin{theorem}\label{res1-24.5}
If $d=\dim H<d_{\max}$, then taking the maximum over all finite sequences of maximal feasible subspaces satisfying $H\subseteq M_0$ and $\dim M_s>d$ gives
\begin{equation}\label{eq:24.5}
\boxed{\beta(H)=d-\max_{M_0,\ldots,M_s} c(M_0,\ldots,M_s).}
\end{equation}
Moreover, $0\le\beta(H)\le\rho(H)\le d$, where $\rho(H)$ is given by \eqref{eq:23.3}.
\end{theorem}

\begin{proof}
Let $c_*$ be the maximum in \eqref{eq:24.5}. An admissible sequence exists, and \eqref{eq:24.4} gives $c(M_0,\ldots,M_s)\in\{0,\ldots,d\}$. The maximum is therefore attained even over an infinite field. For a sequence attaining $c_*$, the path constructed in Section~\ref{s:24.5} gives $\beta(H)\le d-c_*$.

Choose a path $H=H_0,\ldots,H_m$ as in Definition~\ref{res4-24.4} that attains the minimum in \eqref{eq:24.3}. Its minimum dimension is $d-\beta(H)$. For each $j$, choose a maximal feasible subspace $M_j$ containing $H_j$. The sequence is admissible since $H\subseteq M_0$ and $\dim M_m\ge\dim H_m=d+1$.

Consecutive subspaces on the path are nested. For $1\le j\le m$ we have
$$
\begin{aligned}
\dim(M_{j-1}\cap M_j)
 &\ge \dim(H_{j-1}\cap H_j)\\
 &=\min\{\dim H_{j-1},\dim H_j\}\\
 &\ge d-\beta(H).
\end{aligned}
$$
Taking the minimum in \eqref{eq:24.4} gives
$$
c_*\ge c(M_0,\ldots,M_m)\ge d-\beta(H).
$$
Together with $\beta(H)\le d-c_*$, this proves \eqref{eq:24.5}.

Let $K$ be feasible with $\dim K>d$. Descend one dimension at a time from $H$ to $H\cap K$, then ascend within $K$ until the dimension reaches $d+1$. The minimum dimension on this path is $\dim(H\cap K)$, so
$$
\beta(H)\le d-\dim(H\cap K).
$$
Taking the minimum over $K$ gives $\beta(H)\le\rho(H)$ by \eqref{eq:23.3}. The bounds $0\le\beta(H)$ and $\rho(H)\le d$ follow from the definitions.
\end{proof}

Equation \eqref{eq:23.3} considers only the intersection of the starting and final subspaces. Equation \eqref{eq:24.5} allows the common directions to change at each transition. In the example in Section~\ref{s:23.18}, $\rho(H)=n$, whereas $\beta(H)=1$, so the gap between the two quantities can be arbitrarily large.

\begin{corollary}\label{res2-24.6}
If $1\le d=\dim H<d_{\max}$, the following are equivalent. The first is that $\beta(H)\le1$. The second is that a subspace admitting a direct extension can be reached from $H$ by finitely many dimension-preserving exchanges.
\end{corollary}

\begin{proof}
An exchange factors through the intersection as in Section~\ref{s:24.5}, so the second condition implies $\beta(H)\le1$.

Conversely, stop a path realizing $\beta(H)\le1$ when it first reaches dimension $d+1$. Until the final step its dimensions alternate between $d$ and $d-1$. For a segment $U\supset A\subset V$ at levels $d,d-1,d$, delete the detour if $U=V$. Otherwise
$$
d-1=\dim A\le\dim(U\cap V)<d .
$$
Thus $A=U\cap V$ and $U,V$ are adjacent. Replacing each such segment gives an exchange path ending at a directly extendable vertex.
\end{proof}

This conclusion can also be read from Theorem~\ref{res1-24.3}. If the value in \eqref{eq:24.4} is at least $d-1$, then after consecutive repetitions of maximal subspaces have been removed, every term with a neighbor has dimension at least $d-1$, and a term of dimension exactly $d-1$ is impossible. Such a term would be contained in a neighboring term, contradicting maximality. The sequence therefore gives a path in $T_d$ to a subspace of larger dimension.

To decide whether $\beta(H)\le2$, consecutive maximal subspaces need only intersect in dimension at least $d-2$. Maximal subspaces of dimension $d-1$ can now occur along the path, so looking only at $T_d$ may miss some paths.

% U010
\subsection{The dimension filtration and its connected components}\label{s:24.9}

For an integer $t\ge0$, let
\[
\mathcal P_{\ge t}(\Delta)
=\{H\in\mathcal P(\Delta):\dim H\ge t\}\]
with the order still given by inclusion. Viewing the poset as a category, there is a unique arrow $U\to V$ precisely when $U\subseteq V$. Write $|P|$ for the geometric realization of the order complex of the poset $P$. The order complex has the elements of $P$ as vertices and the strict chains $U_0\subsetneq\cdots\subsetneq U_q$ as $q$-dimensional simplices. This is also the complex obtained from the nerve of the poset category by discarding the degenerate simplices.

For an edge $U\subsetneq V$, extend a basis of $U$ by $v_1,\ldots,v_a$ to a basis of $V$. Refine the edge in either direction along
$$
U=U_0\subsetneq\cdots\subsetneq U_a=V,\qquad
U_j=U+\langle v_1,\ldots,v_j\rangle .
$$
Each $U_j$ is feasible and $\dim U_j=\dim U+j\ge t$. The edge components are exactly the connected components of the realization since every simplex lies in one edge component and each such subcomplex is open and closed. Thus connectivity at threshold $t$ is equivalent to a path of unit dimension changes above or at $t$.

With $d=\dim H<d_{\max}$ as above, write $C_t(H)$ for the component of $|\mathcal P_{\ge t}|$ containing $H$, for $0\le t\le d$. Lowering the threshold step by step from $d$ gives
\begin{equation}\label{eq:24.6}
\beta(H)=d-\max\{t:0\le t\le d,\ C_t(H)
\text{ contains a vertex of dimension greater than }d\text{}\}.
\end{equation}
This order complex has different edges from $G_d$. Two distinct subspaces of the same dimension are incomparable in the poset. An exchange between them is represented by a two-edge path through their intersection when that intersection lies in the filtration level. For example, two distinct lines are adjacent in $G_1$, but their intersection is zero, so they cannot be joined through it in $\mathcal P_{\ge1}$.

As $t$ decreases, there is a natural inclusion $\mathcal P_{\ge t+1}\subseteq\mathcal P_{\ge t}$. Each old connected component lies in a new component. Several old components may merge, and new vertices may appear. The lowest level contains the zero subspace, which is contained in every object, so every strict chain lies in a simplex together with the zero subspace. The entire order complex is a cone with the zero subspace as its apex.

Fix a threshold $t$ and a maximal feasible subspace of dimension at least $t$, denoted by $M$. Let
\[
P_t(M)=\{U\le M:\dim U\ge t\}.
\]
Its greatest element is $M$, so $|P_t(M)|$ is also a cone. For any finite strict chain of feasible subspaces, take its largest element and choose a maximal feasible subspace containing it. Thus these subcomplexes cover $|\mathcal P_{\ge t}|$, with each simplex lying entirely in a single member of the cover.

Given $M_1,\ldots,M_a$, the subspaces belonging to every $P_t(M_j)$ are precisely the subspaces of the intersection $M_1\cap\cdots\cap M_a$ of dimension at least $t$. If the intersection has dimension less than $t$, there are no objects; otherwise, the intersection itself is the greatest element. For two maximal subspaces, this condition explains the role of intersections of consecutive subspaces in \eqref{eq:24.4}.

In the four-block example of Section~\ref{s:23.18}, the starting subspace has dimension ten. At threshold ten it is isolated, since it is maximal and no larger subspace contains it. At threshold nine, the explicit path already given reaches dimension eleven. We now give an example in which lowering the threshold from two to one is still not enough.

% U011
\section{An isolated plane in the exchange graph}\label{s:24.11}

Take $k=\mathbf F_2$ and $D=\{1,\ldots,7\}$. The nine sets listed below are $F_1,\ldots,F_9$, in order. Together with their subsets they form $\Delta$. As before, we write vertex sets by concatenating digits: for example, $135$ denotes $\{1,3,5\}$.
\begin{equation}\label{eq:24.7}
135,\quad2347,\quad1346,\quad1236,\quad567,\quad
2457,\quad167,\quad3467,\quad1456 .
\end{equation}
No one of the nine sets contains another. To obtain the minimal nonfaces, list all sets that are not contained in any of the nine but become contained in one of them upon deletion of any vertex:
\[
\begin{gathered}
124,\ 125,\ 235,\ 345,\ 246,\ 256,\ 356,\\
127,\ 137,\ 147,\ 157,\ 357,\ 267,\ 4567 .
\end{gathered}
\]
For example, the three edges of $356$ occur in $135,1346,567$, respectively, but the three vertices never occur together. Thus this is not a flag complex.

The coordinates of a relation vector correspond to the nine facets. To encode a column vector as an integer, set $\operatorname{enc}(x)=\sum_{j=1}^9 2^{j-1}x_j$, where $x_j$ is read as zero or one. Below, we use integers to denote their decoded vectors when listing vectors or giving generators inside angle brackets. Vector addition corresponds to bitwise XOR $\oplus$ of the codes. For example, $190=2+4+8+16+32+128$, so the nonzero coordinates are $2,3,4,5,6,8$.

Consider
\[
H=\langle190,294\rangle,\qquad K=\langle114,139,318\rangle .
\]
The nonzero elements of $H$ are $190,294,408$. The nonzero elements of $K$ are $114,139,249,\allowbreak 318,332,\allowbreak 437,455$. Their dimensions are two and three, respectively, and $H\cap K=0$. We give matrices certifying feasibility for $H$ and $K$, and then prove that no other two-dimensional feasible subspace can be reached from $H$ by dimension-preserving exchanges.

The following table lists all the columns in \eqref{eq:24.1}. The first entry in each row is the vertex set $B$, and the next two entries give the integer encodings of the nine-bit vectors for $H$ and $K$, respectively. Within each tuple, the entries are listed in increasing order of the corresponding vertices of $B$. Columns for unlisted indices are zero.
\begin{equation}\label{eq:24.8}
\begin{array}{c|r|r}
B&(p_i)_{i\in B}\text{ for }H&(p_i)_{i\in B}\text{ for }K\\ \hline
124&(34,388,89)&(162,260,89)\\
125&(34,277,200)&(48,389,74)\\
235&(1,304,206)&(389,48,74)\\
345&(304,1,206)&(352,89,198)\\
246&(388,88,35)&(389,89,35)\\
256&(276,200,35)&(336,140,35)\\
356&(304,206,1)&(336,140,35)\\
127&(34,208,269)&(162,336,13)\\
137&(178,64,269)&(162,336,13)\\
147&(178,64,269)&(162,89,260)\\
157&(178,64,269)&(48,198,265)\\
357&(304,206,1)&(48,198,265)\\
267&(208,34,269)&(465,35,13)\\
4567&(24,200,34,269)&(89,140,35,265)
\end{array}
\end{equation}
Take $B=356$ and $H$ as an example. First express the three integers as sums of powers of two to read off the nonzero coordinates.
\[
304\longleftrightarrow\{5,6,9\},\qquad
206\longleftrightarrow\{2,3,4,7,8\},\qquad
1\longleftrightarrow\{1\}.
\]
By \eqref{eq:24.7}, the facets in the first group omit $3$, those in the second omit $5$, and those in the third omit $6$. The three groups partition the nine positions, so the sum of the columns is the all-ones vector.

The support of $190$ meets the three groups above in sets of sizes $2,4,0$, respectively. The support of $294$ is $\{2,3,6,9\}$, and the intersection sizes are $2,2,0$, respectively. All these sizes are even, so each column annihilates both relations. The remaining cells can be checked in the same way; in general, the column-sum condition only requires each row to contain an odd number of ones. By \eqref{eq:24.1}, both subspaces are feasible.

To verify that no feasible subspace has dimension greater than three, we must check \eqref{eq:24.1} for many candidate subspaces. Over the binary field, we can test feasibility using intersections and unions of vertex sets.

The weight of a nine-bit vector $x$ is the number of ones in it. Its coordinate sum is one if and only if its weight is odd. For $x$ of odd weight, set
\[
C(x)=\bigcap_{j:x_j=1}F_j .
\]
This is a subset of the original seven vertices. For a candidate subspace $A\le E_{\Sigma=0}$, each $a\in A$ has even weight, so $x+a$ still has odd weight. Set
\[
S_A(x)=\bigcup_{a\in A} C(x+a).
\]

\begin{lemma}\label{res3-24.7}
$A$ is feasible if and only if every odd-weight vector $x$ satisfies $S_A(x)\in\Delta$.
\end{lemma}

\begin{proof}
In the affine quotient of $\sum_j x_j=1$ by $A$, let $L_i(A)$ be the affine hull of the points $[e_j]$ with $i\in F_j$. An affine combination of these points represents $[x]$ precisely when its coefficient vector belongs to $x+A$. Each vector in $x+A$ has odd weight, so
$$
\begin{aligned}
[x]\in L_i(A)
&\iff \text{some }a\in A\text{ satisfies }(x+a)_j=0
       \text{ whenever }i\notin F_j\\
&\iff i\in\bigcup_{a\in A}C(x+a)=S_A(x).
\end{aligned}
$$
The choice of $a$ may depend on $i$. Hence $S_A(x)$ is exactly the set of indices of the affine subspaces containing $[x]$. Each face already has a common marked point. By~\cite[Theorem~6.6]{GIV}, $A$ is feasible precisely when every $S_A(x)$ is a face.
\end{proof}

In particular, if $A=k h$, it suffices to test $C(x)\cup C(x+h)$. This criterion suffices to list all the feasible lines used below.

% U012
\subsection{Ruling out adjacent spaces}\label{s:24.14}

Flipping the first bit gives a bijection between odd-weight and even-weight nine-bit vectors. There are therefore $256$ of each, and excluding zero leaves only $255$ nonzero even-weight candidates. Over the field with two elements, a line has just one nonzero element, so there is no need to identify distinct vectors that are scalar multiples of one another.

For each candidate $h$ and each odd-weight vector $x$, compute $C(x)\cup C(x+h)$ and check whether it is contained in one of the facets listed in equation~\eqref{eq:24.7}. If the union is contained in no facet for even one such $x$, discard $h$. For example, take $h=3$ and $x=1$. Then $x\oplus h=2$, and the two intersections are exactly $F_1,F_2$. Their union is not contained in any facet, so $3$ cannot be used.

The $50$ codes that remain are, in order,
\begin{equation}\label{eq:24.9}
\begin{array}{rrrrrrrrrr}
114&119&123&126&139&187&190&215&219&245\\
249&287&294&303&305&311&315&317&318&332\\
343&347&359&363&366&371&373&374&377&378\\
383&408&411&435&437&441&442&447&455&459\\
467&476&479&485&489&497&503&507&509&510 .
\end{array}
\end{equation}
For a plane to be adjacent to $H$, its intersection with $H$ must be a line; denote the nonzero element of this line by $x$. Choose a vector in the plane but outside $H$ and denote it by $y$. The three nonzero elements are exactly $x,y,x\oplus y$, and each must appear in equation~\eqref{eq:24.9}. Conversely, this condition ensures only that the three lines are individually feasible; whether they can be realized simultaneously must be checked separately.

For each of $x=190,294,408$, try the entries outside $H$ in the table as values of $y$. Since $y$ and $x\oplus y$ give the same plane, retain only those choices for which the code of $y$ is smaller than the code of $x\oplus y$. The first two values of $x$ leave four choices each, and the last leaves none. No further enumeration of odd-weight vectors is needed.

Fix $B=356$. For a candidate plane $\langle x,y\rangle$, choose $\alpha,\gamma\subseteq B$. In the row for the $j$-th facet, compute the following at each allowed position $i\in B\setminus F_j$:
\begin{equation}\label{eq:24.10}
x_j\mathbf1_\alpha(i)+y_j\mathbf1_\gamma(i).
\end{equation}
If this value is independent of the allowed position, denote it by $r_j$. The two columns $\alpha,\gamma$ below give the vertex sets explicitly, and the last column lists, in order from $F_1$ to $F_9$, the values $r_j$, with the first bit on the left.
\[
\begin{array}{rrr|cc|c}
x&y&x\oplus y&\alpha&\gamma&(r_1,\ldots,r_9)\\ \hline
190&343&489&\{5\}&\{3,5\}&000110111\\
190&347&485&\{5\}&\{3,5\}&001010111\\
190&373&459&\{3\}&\{3,5\}&001000101\\
190&377&455&\{3\}&\{3,5\}&000100101\\
294&215&497&\{5\}&\{3,5\}&000010110\\
294&219&509&\{5\}&\{3,5\}&001110110\\
294&245&467&\{3\}&\{3,5\}&001010111\\
294&249&479&\{3\}&\{3,5\}&000110111
\end{array}
\]
The final entry in each row contains an odd number of ones. If the plane were feasible, each column $p_i$ for $B$ would annihilate both $x$ and $y$, giving
\[
\begin{aligned}
0&=\sum_{i\in\alpha}\langle x,p_i\rangle+
\sum_{i\in\gamma}\langle y,p_i\rangle\\
&=\sum_{j=1}^9 r_j\sum_{i\in B\setminus F_j}p_i(F_j)
=\sum_{j=1}^9r_j=1 .
\end{aligned}
\]
The expansion uses the vanishing at disallowed positions and the constancy of \eqref{eq:24.10} on the allowed positions of each facet row. The row-sum condition reduces the expression to $\sum_{j=1}^9 r_j$, which is one because an odd number of the $r_j$ are one. This is precisely the certificate of infeasibility in \cite[Proposition~5.2]{GIV}, with the functional at position $i$ taken to be $\mathbf1_\alpha(i)x+\mathbf1_\gamma(i)y$.

When $x=190,y=343$, read off $x_j,y_j$ in order from the least significant bit to the most significant bit. In this case $\alpha=\{5\},\gamma=\{3,5\}$, so the values at positions $3,5,6$ are $y_j,x_j+y_j,0$, respectively. Removing the positions disallowed by equation \eqref{eq:24.7} gives
\[
\begin{array}{c|ccccccccc}
j&1&2&3&4&5&6&7&8&9\\ \hline
x_j&0&1&1&1&1&1&0&1&0\\
y_j&1&1&1&0&1&0&1&0&1\\
B\setminus F_j&6&56&5&5&3&36&35&5&3\\
r_j&0&0&0&1&1&0&1&1&1
\end{array}
\]
For example, for facet $F_2$, positions $5,6$ give $1+1,0$, respectively, and the two values agree. For facet $F_7$, positions $3,5$ give $1,0+1$, which also agree. There are five ones among the $r_j$, so their sum in $\mathbf F_2$ is nonzero. The certificates in the table above rule out the other seven candidates in the same way.

\begin{proposition}\label{res0-24.8}
For the data in equation~\eqref{eq:24.7}, $H$ is isolated in $G_2$, and $\beta(H)=\rho(H)=2$.
\end{proposition}

\begin{proof}
Equation \eqref{eq:24.8} certifies feasibility of $H,K$, and Section~\ref{s:24.14} excludes every neighbor of $H$. A feasible extension containing $v\notin H$ would give the neighbor $kx+kv$ for any $0\ne x\in H$. Since $\dim K=3>2=\dim H$, Corollary~\ref{res2-24.6} and Theorem~\ref{res1-24.5} give
$$
2\le\beta(H)\le\rho(H)\le\dim H=2 .
$$
This proves both equalities.
\end{proof}

The isolation proof uses a finite check of feasible lines, not a classification of all three-dimensional spaces. To show that one must first return to the zero subspace, there is no need to know whether the eventual destination is unique.

Continue the enumeration upward from all feasible lines. Once the feasible subspaces at level $a$ are known, take each such subspace $A$ and, for each vector $v$ decoded from an entry in equation~\eqref{eq:24.9}$\,$ with $v\notin A$, form
\[
A+kv=A\ \cup\ \{x\oplus v:x\in A\}.
\]
Identify candidates with the same set of vectors, then test them using Lemma~\ref{res3-24.7}. This misses no feasible subspace of dimension $a+1$: given any basis of such a subspace, the first $a$ vectors span a feasible subspace, and the last vector spans a feasible line. After duplicates are removed, the numbers of subspaces to test at levels two through four are $1145,1080,26$, respectively. No candidate passes at level four, so by downward closure there are no feasible subspaces of dimension four or higher.

The accompanying program also tests the same candidates by treating each allowed position in equation \eqref{eq:24.1} as an unknown and using elimination over the field with two elements. The two tests agree on every candidate. At each level, adjacency is determined by intersection dimension, and direct extendibility by containment in a subspace at the next level. This gives
\[
\begin{array}{c|r|r|c|c}
d&\text{Vertices}&\text{Directly extendible}&
\text{Component sizes}&\text{Maximum finite distance}\\ \hline
0&1&1&1&0\\
1&50&37&50&1\\
2&32&7&31,\ 1&2\\
3&1&0&1&\text{None}
\end{array}
\]
The last column is computed by traversing the graph level by level, starting simultaneously from all directly extendible vertices. The level at which a vertex is first reached, counting the starting vertices as level zero, is its distance to the nearest directly extendible vertex. Unreached vertices are excluded from the finite maximum.

The only three-dimensional feasible subspace is $K$, so $\mu_{\mathbf F_2}=9-3=6$. Starting from $H$, the ambient dimension is seven and must temporarily rise to nine before it can drop to six. One can also check the seven directly extendible planes in the table. They are all hyperplanes of $K$ and correspond bijectively to the seven nonzero linear functionals on $K$.

Choose a vertex $w$ in the original complex. Add two new vertices $u,v$, replace each old facet $F$ by $F\cup\{u\}$, and add one more facet $\{v,w\}$. The resulting complex is connected because $u$ is adjacent to every old vertex and $v$ is adjacent to $w$. Call the coordinate corresponding to the added facet the last coordinate.

Write $e$ for the coordinate vector of the new facet. For the nonedge $\{u,v\}$, the support and sum conditions force
$$
p_u=e,\qquad p_v=\mathbf1-e .
$$
Thus every feasible relation has final coordinate zero. Old minimal nonfaces remain minimal, and restricting their assignments to the old rows proves feasibility there.

Conversely, extend each old relation by zero. For an old minimal nonface $B$, put a single one in its new row at some $i\in B\setminus\{w\}$, possible since $\{w\}$ is a face. The new minimal nonfaces are $\{v,t\}$ for $t\ne v,w$. Indeed, any nonface containing $u$ but not $v$ remains a nonface upon deleting $u$. For each new pair use $p_t=e$ and $p_v=\mathbf1-e$.

Extension $H\mapsto H\times\{0\}$ and restriction are inverse, preserving inclusion and dimension. Iteration gives arbitrarily large connected examples with the same exchange graphs and minimum temporary drops.

The original three-element minimal nonface $356$ nevertheless persists. For a flag complex, a relation space is feasible if and only if each of its lines is feasible~\cite[Corollary~5.6]{GIV}. The situation in the preceding table, where all three lines pass but the plane itself fails, cannot occur for flag complexes.

% U013
\section{Realization of linear conditions by flag complexes}\label{s:25.1}

We retain the setup of Section~\ref{s:23.8}. Let $\Delta$ be a flag complex, and let $\mathcal F_v$ be the set of all facets containing the vertex $v$. Two distinct vertices $v,w$ form an edge if and only if $\mathcal F_v\cap\mathcal F_w\ne\varnothing$. If $\mathcal F_v$ and $\mathcal F_w$ are disjoint, a feasible function space $L\le k^{\mathcal F}$ must contain a function that is identically zero on $\mathcal F_v$ and identically one on $\mathcal F_w$.

First suppose the second support is a singleton. If it corresponds to position $i$ and the first support specifies a set $N$ of positions where the function must vanish, we need a function $c$ on the positions satisfying
\begin{equation}\label{eq:25.1}
c(i)=1,\qquad c(j)=0\quad(j\in N).
\end{equation}
To formulate this as a separate problem, take a finite coordinate set $I$ with $|I|=n\ge2$. Let $\mathcal R$ be a family of distinct requirements, each of the form $(i,N)$, where $i\in I$ and $N\subseteq I\setminus\{i\}$. Assume that each $i$ occurs at least once as a first component. We say that $C\le k^I$ satisfies $\mathcal R$ if, for each $(i,N)$, there exists a function $c\in C$ satisfying \eqref{eq:25.1}.

Different requirements may be met by different functions. If a single function had to satisfy all the conditions, the same coordinate might be required to take the value one in one requirement and zero in another, creating an immediate contradiction unrelated to the original problem.

Choose a basis of $C$ and use its elements $c_1,\ldots,c_a$ as the rows of a matrix. The $i$-th column is the vector $v_i=(c_1(i),\ldots,c_a(i))^{\mathsf T}\in k^a$. Every $c\in C$ is a linear combination of these rows, so there is a linear functional $\lambda:k^a\to k$ such that $c(i)=\lambda(v_i)$ holds for all $i$.

Thus equation~\eqref{eq:25.1} has a solution in $C$ if and only if
\begin{equation}\label{eq:25.2}
v_i\notin\langle v_j:j\in N\rangle .
\end{equation}
Necessity follows by applying $\lambda$. For sufficiency, adjoin $v_i$ to a basis of the indicated span and extend the resulting independent set to a basis of $k^a$. Choose $\lambda$ to take the value one on $v_i$ and zero on the other basis vectors. Its coefficients define a linear combination of the row basis, giving the required $c\in C$. Changing the row basis simply applies the same invertible linear transformation to all columns.

Alternatively, write each $(i,N)$ as a row, entering a one at $i$ and zeros at the positions in $N$, and leaving the other entries blank. Choosing in $C$ a function for each requirement gives a completion of rank at most $\dim C$. Conversely, the row space of any completion satisfies all the requirements. Thus the smallest possible $\dim C$ is the minimum completion rank of this partially specified matrix.

For example, take $I=\{1,2,3\}$ and let the three requirements be $(1,\{2\}),(2,\{3\}),(3,\{1\})$, in that order. Over the two-element field, we can take
\[
\begin{pmatrix}1&0&1\\1&1&0\\0&1&1\end{pmatrix}.
\]
The three rows sum to zero, and the first two are linearly independent, so the rank is two. If a completion had rank one, the three rows, each nonzero because it has a prescribed one, would have to be identical over the two-element field. But the second entry of the first row is zero, whereas that of the second row is one, a contradiction.

If the elements of $I$ index the facets directly, every feasible function space must contain the constant function one, whereas a space $C$ satisfying the requirements in \eqref{eq:25.1} need not contain the constant function one. To make the prescribed values insensitive to constants, we read each coordinate as the difference of the values at two positions.

Let
\[
P_i=\{i_0,i_1\},\qquad
\Omega=\{\star\}\sqcup\bigsqcup_{i\in I}P_i .
\]
Here $\star$ is an extra position that will later index a facet. It is distinct from the index $*$ used in the introduction for the fixed observation. Define
\begin{equation}\label{eq:25.3}
\nabla_I:k^\Omega\longrightarrow k^I,\qquad
(\nabla_I g)(i)=g(i_1)-g(i_0).
\end{equation}
For $c\in k^I$, define $\sigma c\in k^\Omega$ by
$$
(\sigma c)(\star)=(\sigma c)(i_0)=0,\qquad
(\sigma c)(i_1)=c(i)\quad(i\in I).
$$
Then $\nabla_I\sigma c=c$. Every $g\in\ker\nabla_I$ is constant on each $P_i$, with the unique expansion
$$
g=g(\star)\mathbf1+\sum_{i\in I}\bigl(g(i_0)-g(\star)\bigr)\mathbf1_{P_i}.
$$
Thus
\[
\ker\nabla_I=S_I=\langle\mathbf1,\mathbf1_{P_i}:i\in I\rangle,\qquad
\dim S_I=n+1 .
\]
For $S_I\subseteq L$ we have $\nabla_I^{-1}(\nabla_I(L))=L$, since two functions with the same differences differ by an element of $S_I$. We construct the complex so that every feasible $L$ contains $S_I$.

% U014
\subsection{Facet table and difference map}\label{s:25.4}

For each $i$, introduce three vertices $s_{i,1},s_{i,0},B_i$, and for each requirement $(i,N)$, introduce one vertex $A_{i,N}$. These symbols denote distinct vertices. The table below defines the support $\mathcal S(v)\subseteq\Omega$ of each vertex, namely the set of positions at which it occurs.
\begin{equation}\label{eq:25.4}
\begin{array}{c|l}
v&\mathcal S(v)\\ \hline
s_{i,1}&P_i\\
s_{i,0}&\Omega\setminus P_i\\
B_i&\{i_1\}\\
A_{i,N}&\{\star,i_0\}\ \cup\ \displaystyle\bigcup_{j\in N}P_j
\end{array}
\end{equation}
For each $\omega\in\Omega$, set $F_\omega=\{v:\omega\in\mathcal S(v)\}$. Denote the simplicial complex consisting of these sets and all their subsets by $\Delta(\mathcal R)$. We first verify that the sets $F_\omega$ are exactly its facets.

If $\omega,\omega'$ lie in distinct two-point blocks, some $P_i$ contains the first but not the second. Thus $s_{i,1}$ belongs to $F_\omega$ but not to $F_{\omega'}$, whereas the reverse holds for $s_{i,0}$. If one position is $\star$, choose the block containing the other position; the same two complementary labels still distinguish them.

Within a single block, $B_i$ belongs to $F_{i_1}$ but not to $F_{i_0}$. Choose any requirement with first component $i$. Then $A_{i,N}$ belongs to $F_{i_0}$ but not to $F_{i_1}$. This is where we use the assumption that each $i$ occurs at least once.

Thus, for distinct positions $\omega,\omega'\in\Omega$, neither $F_\omega$ nor $F_{\omega'}$ contains the other. By definition, there are no other facets. Every support is nonempty, so every given label is a vertex. There are $3n+|\mathcal R|$ vertices and $f=2n+1$ facets.

A set of vertices lies in a common facet if and only if their supports have a common position. Thus, to show that the complex is flag, it suffices to show that pairwise intersecting supports have a common point.

If $B_i$ occurs, its support consists only of $i_1$, so every other support must contain $i_1$. If no $B_i$ occurs but some $s_{j,1}$ does, every support must meet $P_j$. Distinct two-point blocks are disjoint, so no other positive label $s_{i,1}$ can occur. Any complementary label $s_{i,0}$ that occurs must satisfy $i\ne j$ and hence contains all of $P_j$ in its support.

It remains to consider $A_{i,N}$. Its support meets $P_j$ in only two cases. If $i=j$, it contains $j_0$ in that block. If $j\in N$, it contains all of $P_j$. Thus, in the case with a positive label $s_{j,1}$ but no vertex $B_i$, all supports contain $j_0$. Finally, if no $s_{j,1}$ occurs either, the remaining complementary labels and vertices $A_{i,N}$ all have supports containing $\star$. These three cases exhaust the possibilities, so $\Delta(\mathcal R)$ is a flag complex.

For connectivity, all complementary labels and all vertices $A_{i,N}$ lie together in $F_\star$. Any $s_{i,1}$ is adjacent to $s_{j,0}$ once we choose $j\ne i$, which is possible by $n\ge2$. Also, $B_i$ and $s_{i,1}$ both lie in $F_{i_1}$. Thus every vertex has an edge path to $F_\star$.

Connectivity here refers to the original complex $\Delta(\mathcal R)$. The exchange graph of feasible relation spaces can be highly disconnected. The following isomorphism will let us study the two objects separately.

Using $\omega\mapsto F_\omega$ to identify functions on the facets with $k^\Omega$, let $L\le k^\Omega$ be a feasible function space. Since the supports of $s_{i,0}$ and $s_{i,1}$ are complementary, the only function satisfying \eqref{eq:23.5} with $u=s_{i,0}$ and $v=s_{i,1}$ is $\mathbf1_{P_i}$. Since $L$ also contains the constants, $S_I\subseteq L$. Section~\ref{s:25.1} gives $L=\nabla_I^{-1}(C)$, where $C=\nabla_I(L)$.

For $(i,N)\in\mathcal R$ choose $g\in L$ vanishing on $\mathcal S(A_{i,N})$ with $g(i_1)=1$. Since $i_0$ and all $P_j$ for $j\in N$ lie in this support,
$$
(\nabla_Ig)(i)=1,\qquad (\nabla_Ig)|_N=0 .
$$
Hence $C$ satisfies \eqref{eq:25.1}.

Conversely, suppose $C$ satisfies $\mathcal R$ and let $L=\nabla_I^{-1}(C)\supseteq S_I$. For each $(i,N)$ take a solution $c\in C$. For $g=\sigma c\in L$ as in Section~\ref{s:25.1}, we have
$$
g|_{\mathcal S(A_{i,N})}=0,\qquad g(i_1)=1 .
$$
For a nonedge involving $s_{i,a}$ use its support indicator in $S_I$, or its complement. Distinct $B_i,B_j$ are separated by $\mathbf1_{P_i}$. All $A$-supports contain $\star$. If $j\ne i$ and $A_{i,N},B_j$ form a nonedge, then $j\notin N$, so $\mathbf1_{P_j}$ separates them.

\begin{theorem}\label{res1-25.1}
For any field $k$, the maps between the family of all subspaces $C\le k^I$ satisfying $\mathcal R$ and the family of all feasible function spaces of $\Delta(\mathcal R)$
\[
C\longmapsto\nabla_I^{-1}(C),\qquad L\longmapsto\nabla_I(L)
\]
are mutually inverse and preserve inclusion. Moreover,
\begin{equation}\label{eq:25.5}
\begin{aligned}
\dim\nabla_I^{-1}(C)&=n+1+\dim C,\\
\nabla_I^{-1}(C)\cap\nabla_I^{-1}(C')&=\nabla_I^{-1}(C\cap C').
\end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
The separations in Section~\ref{s:25.4} cover all nonedges, which suffice since the complex is flag. The map $\nabla_I$ is onto and every feasible $L$ contains $\ker\nabla_I=S_I$. Thus $\nabla_I(\nabla_I^{-1}(C))=C$ and
$$
\nabla_I^{-1}(\nabla_I(L))=L+S_I=L .
$$
Both maps preserve inclusion. Restriction gives the exact sequence
$$
0\longrightarrow S_I\longrightarrow \nabla_I^{-1}(C)
\xrightarrow{\ \nabla_I\ } C\longrightarrow 0 .
$$
The dimension formula follows from $\dim S_I=n+1$. The intersection formula holds for any inverse image.
\end{proof}

For $L=\nabla_I^{-1}(C)$ and $L'=\nabla_I^{-1}(C')$, \eqref{eq:25.5} gives
$$
\dim L-\dim(L\cap L')=\dim C-\dim(C\cap C').
$$
Thus exchanges correspond in both directions. Taking orthogonal complements reverses inclusion and preserves exchanges by Section~\ref{s:23.18}. The relation dimension is $2n+1-\dim L=n-\dim C$.

% U015
\subsection{Relation coordinates and isolated subspaces}\label{s:25.8}

We can also specify directly which relation vectors may occur. Let $R=C^\perp\le k^I$. With the coordinate spaces identified with their duals by the standard coordinate pairings, the dual map of $\nabla_I$ is $\nabla_I^*:k^I\to k^\Omega$, given for $h\in k^I$ by
\[
(\nabla_I^*h)_\star=0,\qquad
(\nabla_I^*h)_{i_0}=-h_i,\qquad
(\nabla_I^*h)_{i_1}=h_i .
\]
Since $\langle\nabla_I^*h,g\rangle=\langle h,\nabla_I g\rangle$, we have $\nabla_I^*R\subseteq(\nabla_I^{-1}C)^\perp$. Since $\nabla_I$ is surjective, $\nabla_I^*$ is injective. Thus the left-hand side has dimension $\dim R=n-\dim C$, which by \eqref{eq:25.5} is also the dimension of the right-hand side, so the two spaces are equal. Thus $R\mapsto\nabla_I^*R$ preserves dimension and inclusion.

Fix $(i,N)$ and let $J=I\setminus(N\cup\{i\})$. The existence of a solution $c\in C=R^\perp$ to \eqref{eq:25.1} for this requirement is equivalent to
\begin{equation}\label{eq:25.6}
\forall h\in R,\quad h_i\ne0\ \Longrightarrow\
\text{there exists }j\in J\text{ such that }h_j\ne0 .
\end{equation}
For any solution $c\in R^\perp$ and $h\in R$ we have $h_i=-\sum_{j\in J}c(j)h_j$. Conversely, let $\pi_J$ be projection onto $k^J$. By \eqref{eq:25.6}, $h_i=0$ whenever $h\in R$ and $\pi_J h=0$. Thus $\pi_J h\mapsto h_i$ is well defined on $\pi_J R$. Extend it to $k^J$ and write $h_i=\sum_{j\in J}a_jh_j$ on $R$. Then
$$
c=e_i-\sum_{j\in J}a_je_j\in R^\perp
$$
satisfies $c(i)=1$ and $c|_N=0$.

From now on, take $k=\mathbf F_2$ and integers $r>s\ge3$. Write
\[
X=k^r\setminus\{0\},\quad Y=k^s\setminus\{0\},\quad
I=X\times Y,\quad n=(2^r-1)(2^s-1).
\]
Here $X$ is not the point set used in the block construction in Section~\ref{s:23.8}. Each coordinate is indexed by a pair of nonzero vectors $(x,y)$. We want to be able to meet every requirement with a linear function depending only on $x$, and also with one depending only on $y$.

Choose two nonzero linear functionals $a\in(k^r)^*,b\in(k^s)^*$. To let both $a(x)$ and $b(y)$ meet the same requirement, we can choose the positions required to be zero where both functions vanish, and the position required to be one where both functions take the value one. Specifically, let
\begin{equation}\label{eq:25.7}
\begin{aligned}
N_{a,b}&=\{(x,y)\in I:a(x)=0,\ b(y)=0\},\\
T_{a,b}&=\{(x,y)\in I:a(x)=1,\ b(y)=1\}.
\end{aligned}
\end{equation}
For each $i\in T_{a,b}$, add the requirement $(i,N_{a,b})$. Taking all nonzero $a,b$ gives $\mathcal R$. Every $i=(x,y)$ occurs, since for each of its two nonzero vectors we can choose a functional that takes the value one there.

Condition \eqref{eq:25.1} requires only that a function exist for each $i$. Even with $N_{a,b}$ fixed, there is as yet no reason for a single function to take the value one throughout $T_{a,b}$. For the pairs considered in the exchange argument below, the shared hyperplane and the two-element field will force a single function to take the value one throughout $T_{a,b}$.

In $k^I$, take
\[
C_X=\{(x,y)\mapsto a(x):a\in(k^r)^*\},\qquad
C_Y=\{(x,y)\mapsto b(y):b\in(k^s)^*\}.
\]
The nonzero vectors in each factor include its standard basis vectors, so both restriction maps are injective, and the spaces have dimensions $r,s$, respectively. By \eqref{eq:25.7}, the same requirement can be met using either $a(x)$ or $b(y)$. Thus both spaces meet all the requirements.

Choose $s$ positions $i_j=(e_j,e'_j)$, where $e_j$ and $e'_j$ are standard basis vectors of the two factors, respectively. For position $j$, take $a,b$ both to be the functionals that read off coordinate $j$. Then $i_j\in T_{a,b}$, while every $i_\ell$ with $\ell\ne j$ lies in $N_{a,b}$.

For any subspace $C\le k^I$ satisfying $\mathcal R$, the restriction of $C$ to these $s$ positions contains every standard basis vector, so the image of the restriction is all of $k^s$. Thus $\dim C\ge s$. Let $L_X=\nabla_I^{-1}(C_X)$ and $H_X=L_X^\perp$, and define $L_Y,H_Y$ analogously. Theorem~\ref{res1-25.1} gives
\begin{equation}\label{eq:25.8}
\begin{aligned}
f&=2n+1,\qquad \mu_k(\Delta(\mathcal R))=n+1+s,\\
\dim L_X&=n+1+r,\qquad \dim H_X=n-r,\qquad\dim H_Y=n-s .
\end{aligned}
\end{equation}
In particular, when $r=s+1$, the starting point differs from the optimum by exactly one dimension. It remains to show that not even a first exchange is possible. To do so, we must rule out both deleting a direction from $C_X$ and retaining a hyperplane while adding a direction from outside the space.

Identify $C_X$ with $(k^r)^*$. Each of its hyperplanes can be written as
\[
U_w=\{\ell(x):\ell\in(k^r)^*,\ \ell(w)=0\},\qquad
0\ne w\in k^r .
\]
Indeed, every hyperplane is the kernel of a nonzero linear functional, and every element of the double dual is given by evaluation at some $w$. Over the two-element field, the only nonzero scalar is one, so $w$ is unique.

For any $y\in Y$, every function in $U_w$ vanishes at $(w,y)$. At least one requirement prescribes a one at that position, so $U_w$ does not satisfy $\mathcal R$. Every proper subspace is contained in some hyperplane, and if the subspace met the requirements, then so would that hyperplane. Thus $C_X$ has no proper subspace that meets the requirements.

Now suppose there is an $r$-dimensional space $C'$ that meets the requirements and whose intersection with $C_X$ is $U_w$. Choose $t\in C'\setminus U_w$. Then
\begin{equation}\label{eq:25.9}
C'=U_w\oplus kt,\qquad t\notin C_X .
\end{equation}
Here $t$ is a function on $I$. For fixed $y$, some function in $C'$ must take the value one at $(w,y)$. Since every function in $U_w$ vanishes there, a function in $C'=U_w\oplus kt$ can take a nonzero value there only if $t(w,y)\ne0$. Over the two-element field, that value must be one, so
\begin{equation}\label{eq:25.10}
t(w,y)=1\qquad(y\in Y).
\end{equation}
The values along the entire row $x=w$ are now determined. To control how the other rows depend on $y$, first determine the subspace of $C'$ consisting of functions that vanish at the specified positions.

Fix a linear functional $a$ with $a(w)=1$ and a nonzero linear functional $b$, and write $N=N_{a,b}$. If $\ell(x)\in U_w$ vanishes on $N$, choose any nonzero $y_0\in\ker b$. Such a choice is possible because $s\ge3$ ensures that such a $y_0$ exists. For each nonzero $x\in\ker a$, the pair $(x,y_0)$ lies in $N$, so $\ell$ annihilates $\ker a$. Moreover, $\ell(w)=0$, and $a(w)=1$ gives
\[
k^r=\ker a\oplus kw .
\]
Hence $\ell=0$. For $V_{a,b}=\{g\in C':g|_N=0\}$ this gives $V_{a,b}\cap U_w=0$. By \eqref{eq:25.1}, any position in $T_{a,b}\ne\varnothing$ requires a nonzero element of $V_{a,b}$. Projection into $C'/U_w$ is injective on $V_{a,b}$, so
$$
1\le\dim V_{a,b}\le\dim(C'/U_w)=1 .
$$

Over the two-element field, a one-dimensional space has exactly one nonzero element. Write it as
\[
g_{a,b}(x,y)=t(x,y)+\ell_{a,b}(x),\qquad \ell_{a,b}(w)=0 .
\]
For each $i\in T_{a,b}$, the function that meets $(i,N)$ must be this unique nonzero element. Therefore
\begin{equation}\label{eq:25.11}
g_{a,b}|_{N_{a,b}}=0,\qquad g_{a,b}|_{T_{a,b}}=1 .
\end{equation}
The shared hyperplane and the two-element field together force the same function to work at all these positions. Over a larger field, a one-dimensional space can have several distinct nonzero multiples of a given nonzero element, so this step cannot be carried over without further justification.

\begin{theorem}\label{res1-25.2}
For $r>s\ge3$, the space $C_X$ has no proper subspace satisfying $\mathcal R$, and there is no other $r$-dimensional subspace $C'\le k^I$ that satisfies $\mathcal R$ and has $\dim(C'\cap C_X)=r-1$.
\end{theorem}

\begin{proof}
Section~\ref{s:25.8} proves the first assertion. Suppose \eqref{eq:25.9} holds. For $x\ne w$ in $X$ and $y,y'\in Y$, choose $a,b$ with
$$
a(w)=1,\quad a(x)=0,\qquad 0\ne b\in\langle y,y'\rangle^\perp .
$$
Indeed, $w,x$ are independent over $\mathbf F_2$ and $\dim\langle y,y'\rangle\le2<s$. Both positions lie in $N_{a,b}$. By \eqref{eq:25.11},
\[
t(x,y)=\ell_{a,b}(x)=t(x,y').
\]
Together with \eqref{eq:25.10} this makes $t$ constant on every row, although $a,b$ may depend on the positions.

Now fix $a,b$ with $a(w)=1$ and $b\ne0$. Choose $y_0,y_1\in Y$ with $b(y_0)=0$ and $b(y_1)=1$. Since $g_{a,b}$ is constant on each row, \eqref{eq:25.11} gives
$$
g_{a,b}(x,y)=
\begin{cases}
g_{a,b}(x,y_0)=0,&a(x)=0,\\
g_{a,b}(x,y_1)=1,&a(x)=1 .
\end{cases}
$$
Hence $t(x,y)=a(x)+\ell_{a,b}(x)$, contrary to $t\notin C_X$.
\end{proof}

All three steps are necessary. First, the shared hyperplane $U_w$ forces the admissible function to be unique. Then two arbitrary values of $y$ are linked through the same kernel. Only the final choice of fixed $a,b$ establishes that the function, now independent of $y$, is linear.

\begin{corollary}\label{res2-25.3}
In the connected flag complex above, $H_X$ is an isolated vertex of $G_{n-r}$, cannot be extended directly, and satisfies
\begin{equation}\label{eq:25.12}
2\le\beta(H_X)\le s .
\end{equation}
\end{corollary}

\begin{proof}
By Theorem~\ref{res1-25.1}, a direct extension of $H_X$ would give a proper subspace of $C_X$ satisfying $\mathcal R$. A neighbor would give another solution $C'$ with $\dim C'=r$ and $\dim(C'\cap C_X)=r-1$. Theorem~\ref{res1-25.2} excludes both. Since $\dim H_Y=n-s>n-r=\dim H_X$, Corollary~\ref{res2-24.6} gives $\beta(H_X)\ge2$.

Refine
$$
C_X\subseteq C_X+C_Y\supseteq C_Y
$$
by extending bases one vector at a time on each side. Each intermediate space $C$ contains $C_X$ or $C_Y$, so it satisfies $\mathcal R$. On the corresponding path of relation spaces,
$$
\dim H_X-\dim\bigl(\nabla_I^{-1}(C)^\perp\bigr)
=\dim C-r\le\dim(C_X+C_Y)-r\le s.
$$
Stop at the first improvement to obtain $\beta(H_X)\le s$.
\end{proof}

For example, when $r=4,s=3$, we have $n=15\cdot7=105$ and hence $f=211$. The current linear ambient dimension is $110$, and the minimum representation dimension is $109$. Although they differ by only one dimension, no path succeeds if the ambient dimension is allowed to rise temporarily only to $111$. Equation \eqref{eq:25.12} only bounds the required peak ambient dimension between $112$ and $113$.

Even when a relation space is feasible whenever all its lines are feasible, there may be no new direction that gives a feasible first exchange.

Over the binary field there are $2^r-1$ nonzero choices of $a$ and $2^s-1$ nonzero choices of $b$. Distinct nonzero linear functionals have distinct kernels, and adjoining the zero vector to each of the two projections of $N_{a,b}$ recovers the two kernels. Thus distinct pairs $(a,b)$ cannot give the same $N_{a,b}$. Each $T_{a,b}$ has $2^{r-1}2^{s-1}$ positions. The formula for the number of vertices in Section~\ref{s:25.4} now becomes
\[
3n+n2^{r+s-2}.
\]
\[
\begin{array}{c|r|r|r|r|r}
(r,s)&n&\text{Number of vertices}&f&\dim L_X&\dim L_Y\\ \hline
(4,3)&105&3675&211&110&109\\
(5,3)&217&14539&435&223&221
\end{array}
\]
For the finite check of Section~\ref{s:25.8}, fix $w$ and use the $n$ entries of $t$ as binary unknowns. For $a(w)=1$ and $b\ne0$, the restriction to $N_{a,b}$ must be linear in $x$ alone. For nonzero $x,x'\in\ker a$ and nonzero $y,y'\in\ker b$ impose
$$
\begin{aligned}
t(x,y)&=t(x,y'),\\
t(x,y)+t(x',y)&=t(x+x',y)\qquad(x\ne x').
\end{aligned}
$$
For each $x\ne w$ we can choose $a$ with $a(x)=0$ and $b$ annihilating any two columns, as above. For the remaining row impose $t(w,y)=t(w,y')$ for all $y,y'\in Y$.

For $x\ne w$ choose $a(w)=a(x)=1$ and $b(e'_1)=1$, $b(e'_2)=0$. By \eqref{eq:25.11} the values of $g_{a,b}$ at $(x,e'_1),(w,e'_1),(x+w,e'_2)$ are $1,1,0$. The linear terms $\ell_{a,b}$ cancel, giving
\[
t(x,e'_1)+t(w,e'_1)+t(x+w,e'_2)=0.
\]
For each of the two parameter sets in the table, the accompanying program performs elimination for every $w$, and the resulting solution space always has dimension $r$. Since it already contains $C_X$, the solution space must be $C_X$. This checks only these finite cases; Theorem~\ref{res1-25.2} gives the general result.

% U016
\subsection{First homology of the poset of feasible subspaces}\label{s:25.16}

\begin{example}[Six isolated vertices]

The preceding sections computed exchanges at fixed dimension. We return to the dimension filtration of Section~\ref{s:24.9}, used to compute $\beta(H)$ in~\eqref{eq:24.6}, and ask whether its order complexes have nonzero homology in positive degrees. Let $\Delta_{6,1}$ be the simplicial complex consisting of the six isolated vertices of~\cite[Section~6.3]{GIV}, and work over $\mathbf F_2$. This is also a flag complex. Its six facets are precisely the six singletons.

By~\cite[Theorem~6.6]{GIV}, $H\le E_{\Sigma=0}$ is feasible if and only if the six labeled points $e_i+H$ in $E/H$, where $e_i$ is the standard basis vector of $E$ for the facet $\{i\}$, are pairwise distinct, since each of the corresponding affine spans is a single point. Two points coincide if and only if $e_i+e_j\in H$. Thus the condition is that $H$ contain no vector of weight two.

The only possible nonzero even weights are two, four, and six. Thus the feasible lines are precisely those spanned individually by the fifteen weight-four vectors and the all-ones vector. Adding the all-ones vector to any weight-four vector gives a vector of weight two, so the all-ones line cannot lie in any feasible plane.

In $G_1$, however, this line is joined by an edge to each of the other fifteen lines. Any two distinct lines intersect trivially, so by definition they differ by one exchange. The poset $\mathcal P_{\ge1}$ underlying the realization $|\mathcal P_{\ge1}|$ omits the zero subspace, and no distinct lines contain one another. The all-ones line neither contains another nonzero subspace nor lies in a larger feasible subspace, so it is an isolated vertex of this order complex.

Label each weight-four vector by its two zero coordinates and denote it by $\lambda_{ij}$. We now determine all feasible planes containing the lines spanned by these vectors.

\end{example}

Let $A,B$ be distinct two-element subsets of $\{1,\ldots,6\}$. Write $\mathbf1_A$ for the indicator vector of $A$. Then the sum of the nonzero vectors on the two lines labeled $A,B$ is
\[
(\mathbf1+\mathbf1_A)+(\mathbf1+\mathbf1_B)
=\mathbf1_A+\mathbf1_B=\mathbf1_{A\triangle B}.
\]
If the two pairs share a point, their symmetric difference has size two and the plane they span is not feasible. If the pairs are disjoint, their symmetric difference has size four, and the third nonzero vector also has weight four, with zero coordinates precisely at the remaining pair. A plane over the two-element field has only these three nonzero vectors, so this exhausts the check.

A partition of the six points into three disjoint unordered pairs is called a perfect matching of the six points. The computation above gives a bijection between feasible planes and perfect matchings. There are five choices for the partner of point $1$, then three choices for the partner of the smallest remaining point. The last two points must be paired with each other, giving $5\cdot3=15$ planes in all.

A feasible three-dimensional subspace would contain seven lines, any two spanning a feasible plane. The all-ones line is excluded and the seven pairs would have to be disjoint, whereas $6/2=3$. By downward closure the only nontrivial strict chains in $\mathcal P_{\ge1}$ are line--plane inclusions.

Apart from the isolated all-ones line the order complex is the incidence graph of pairs and perfect matchings. The graph comes from the duad--syntheme model of the generalized quadrangle $W(2)$ \cite[p.~6]{BD}. Its points are the pairs, its lines are the matchings, and incidence means membership. Each matching contains three pairs, and each pair belongs to three matchings. Thus the graph has
$$
|V|=\binom62+15=30,\qquad |E|=3\cdot15=45 .
$$
Each edge joins a line to a plane containing it. Two disjoint pairs extend to a matching. Two intersecting pairs miss three points, so a third pair disjoint from both joins them by a path. Every matching meets a pair, hence the graph is connected.

Use coefficients in any field $\kappa$ for homology, keeping $\mathbf F_2$ for the relation spaces. Summing oriented boundaries along paths gives every difference of two vertices in the connected component. Thus the boundary image is the coordinate-sum-zero subspace there and has rank $30-1=29$. Since $C_2=0$,
$$
\dim_\kappa H_1=\dim_\kappa\ker\partial_1=45-29=16.
$$
Restoring the isolated vertex adds one component, so
\begin{equation}\label{eq:25.13}
\widetilde H_0(|\mathcal P_{\ge1}|;\kappa)\simeq\kappa,\qquad
H_1(|\mathcal P_{\ge1}|;\kappa)\simeq\kappa^{16}.
\end{equation}
For example, take the four pair labels $12,34,15,36$. Consecutive pairs in this cyclic order are disjoint. Insert the following four matchings in order:
\[
(12,34,56),\quad(34,15,26),\quad
(15,36,24),\quad(36,12,45).
\]
This gives a cycle of eight distinct edges. In the signed edge chain oriented along the cycle, the boundary contributions cancel at every vertex. The chain has nonzero edge coefficients, and there are no two-simplices to fill it, so it represents a nonzero homology class. To choose a full basis, take a spanning tree of the thirty-vertex component and add to each edge outside the tree the unique return path in the tree. Each resulting cycle has its own edge outside the tree, so these sixteen cycles are linearly independent.

For the six-point complex above, lower the minimum allowed dimension of a relation space from two to one and then to zero. The first level contains only the fifteen planes, none of which contains another, so its order complex consists of fifteen isolated vertices. The second level adds sixteen lines, giving the graph above together with one isolated vertex. The third level adds the zero subspace. Every previous chain can be extended by placing the zero subspace at the beginning, so the result is the cone on the entire preceding complex.
\[
\begin{array}{c|rrr}
t&2&1&0\\ \hline
\dim_\kappa H_0(|\mathcal P_{\ge t}|;\kappa)&15&2&1\\
\dim_\kappa H_1(|\mathcal P_{\ge t}|;\kappa)&0&16&0
\end{array}
\]
In degree zero the inclusion maps give a three-stage persistence module \cite[Definition~2.3]{Carlsson}. At the middle level, take one basis element for each of the two components: the first for the thirty-vertex graph and the second for the all-ones line. The $H_0$-class of each of the fifteen plane vertices maps to the first basis element, and both middle-level basis elements map to the generator of $H_0$ of the cone, so
\[
\kappa^{15}\longrightarrow\kappa^2\longrightarrow\kappa,
\qquad (a_j)\longmapsto\bigl(\sum_j a_j,0\bigr),\qquad
(u,v)\longmapsto u+v .
\]
In the first step, the original fifteen components merge into one, while a new component appears. The drop in the total number of components from fifteen to two does not by itself reveal these two changes. In the second step, each edge of the eight-edge cycle above forms a triangle with the zero subspace. Sum these triangles with orientations consistent with the direction of the cycle. The edges incident to the zero subspace cancel in pairs, so the sum fills the original cycle.

% U017

\end{document}